\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype,booktabs,needspace,graphicx,array}
\usepackage[letterpaper,margin=1.08in]{geometry}
\usepackage{xcolor}
\usepackage{tikz-cd}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={On genus bounds for Legendrian curves in P3},pdfauthor={Timofey Fedorov},pdfsubject={Legendrian curves, linear normality and geometric genus}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\newcommand{\CC}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\OO}{\mathcal O}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\ZZ}{\mathbb{Z}}

\newcommand{\RR}{\mathbb R}

\numberwithin{equation}{section}

\title[On genus bounds for Legendrian curves in $\PP^3$]{On genus bounds for Legendrian curves in $\PP^3$}
\author{Timofey Fedorov}
\address{National Research University Higher School of Economics, Moscow, \mbox{Russia}.}
\email{tsfedorov@edu.hse.ru}
\date{}

\begin{document}
\raggedbottom
\begin{abstract}
Let $C\subset\mathbb P^3_{\CC}$ be an integral Legendrian curve of degree $d$
and geometric genus $g$. We prove that
$g<\frac12d^{3/2}$. We construct a sequence of smooth linearly normal
Legendrian curves with $d\to\infty$ and $g\sim\frac{2}{3\log 3}d\log d$, giving a negative
answer to Wahl's question on linearly normal contact curves.
We also construct a sequence of singular integral Legendrian curves with $d\to\infty$ and $g\sim\frac14d^{4/3}$.
\end{abstract}
\maketitle
\tableofcontents

\section*{Introduction}
We work over $\CC$. Let $(V,\omega)$ be a four-dimensional
symplectic vector space and put $\mathbb P^3=\mathbb P(V^\vee)$. For $0\ne v\in V$,
let $[v]$ be the point corresponding to $\CC v$ and let $v^\perp$
be the orthogonal complement of $\CC v$ with respect to $\omega$.
The form $\omega$ defines a contact distribution $\mathcal F$ on
$\mathbb P^3$ with fibers
\[
 \mathcal F_{[v]}=\operatorname{Hom}(\CC v,v^\perp/\CC v)
 \subset T_{[v]}\mathbb P^3.
\]
The quotient $T_{\mathbb P^3}/\mathcal F$ is isomorphic to $\OO_{\mathbb P^3}(2)$.
Every algebraic contact structure on $\mathbb P^3$ is projectively
equivalent to this one~\cite[Proposition~3.1]{Lvovski}.
An integral curve in $\mathbb P^3$ is \emph{Legendrian} if its smooth
locus is tangent to $\mathcal F$.

How large can the geometric genus of such a curve be in terms
of its degree? It follows from the arguments of Levcovitz and
McCune~\cite{LM} that every integral
Legendrian curve in $\mathbb P^3$ of degree $d$ and geometric genus
$g$ satisfies $g<\frac{\sqrt3}{2}d^{3/2}$
(see Corollary~\ref{cor:classical}). We strengthen this inequality.

\begin{maintheorem}\label{thm:upper}
Every integral Legendrian curve in $\mathbb P^3$ of degree $d$ and geometric genus
$g$ satisfies
\[
 g<\tfrac12 d^{3/2}.
\]
For $d\geq24$ we also have $g\leq\tfrac12(d-4)^{3/2}+10$.
\end{maintheorem}

For comparison, Castelnuovo's bound for the arithmetic genus of a
nondegenerate integral curve of degree $d$ in $\mathbb P^3$ is
$\lfloor(d-2)^2/4\rfloor$. The singular rational Legendrian curves constructed
in Section~\ref{sec:genus} attain this bound in every odd degree
$d\geq5$.

Levcovitz and McCune also proved that every integral projectively normal Legendrian
curve in $\mathbb P^3$ is a line or a twisted
cubic~\cite[Corollary to Theorem~1]{LM}.

Wahl~\cite[(5.3) and Question~5.5(a)]{Wahl} asked whether the twisted
cubic is the only linearly normal contact curve in $\mathbb P^3$.
In Wahl's terminology, a contact curve is an immersed nondegenerate
Legendrian curve.

\begin{maintheorem}\label{thm:smooth}
For every integer $n\geq0$ there exists a smooth irreducible nondegenerate
linearly normal Legendrian curve $C_n\subset\PP^3$ of degree $d_n$ and genus
$g_n$, where
\[
 d_n=3+5\cdot 3^n,\qquad
 g_n=1+(d_n-3)\left(\frac45+\frac{2n}{3}\right).
\]
In particular, $g_n\sim \frac{2}{3\log 3}\,d_n\log d_n$ as $n\to\infty$.
\end{maintheorem}

In Lemma~\ref{lemma:initial} we construct $C_0$ by embedding a
smooth complete intersection of three diagonal quadrics in $\mathbb P^4$
as a linearly normal Legendrian curve of degree eight in $\mathbb P^3$.

To pass from $C_n$ to $C_{n+1}$, we choose two general points of
$C_n$ and take the cyclic triple cover obtained by adjoining a cube
root of the ratio of the equations of their contact planes.
In Proposition~\ref{prop:cover} we construct a Legendrian embedding
of this cover in $\mathbb P^3$. We use secant lines to separate the
ramification points and the action of the Galois group on sections
of the hyperplane bundle to prove linear normality.

We also construct a sequence of singular Legendrian curves whose
geometric genus grows faster with the degree.

\begin{maintheorem}\label{thm:singular}
There is a sequence $(\Gamma_n)_{n\geq1}$ of singular integral
Legendrian curves in $\PP^3$ such~that
\[
 \deg\Gamma_n=4096n^3+128n^2-2n\qquad\text{for every }n\geq1
\]
and the geometric genus $g(\Gamma_n)$ satisfies
\[
 g(\Gamma_n)=16384n^4+O(n^3)
 =\tfrac14(\deg\Gamma_n)^{4/3}+O(\deg\Gamma_n)
 \qquad(n\to\infty).
\]
\end{maintheorem}

The normalization of the self-dual plane curve constructed
in~\cite[\S2.5, proof of Proposition~C]{FedorovAppell} is a cyclic
cover of $\mathbb P^1$. In Section~\ref{sec:singular} we use three
rational functions on this cover as affine coordinates for a
morphism to $\mathbb P^3$. These functions satisfy the contact
equation. The morphism is birational onto its image $\Gamma_n$ and
sends all the points of one fiber of the cover to a single point.
We compute the degree of $\Gamma_n$ from the poles of these
functions and estimate its geometric genus from the ramification
of the cover.

We now outline the proof of Theorem~\ref{thm:upper}.
Let $C\subset\mathbb P^3$ be an integral Legendrian curve of
geometric genus $g$. We ask how far one must
expand a homogeneous form along $C$ to determine it uniquely.
At each smooth point of $C$, the contact plane singles out a line
in the normal space of $C$. In Subsection~\ref{sec:resolution} we
use a general plane projection to choose a sequence of point
blowups of $\mathbb P^3$ after which the strict transform of $C$ is
smooth. We show that these lines extend to a line subbundle of
the normal bundle of the strict transform.

We use this subbundle to define a weighted order of vanishing
along $C$, with weights one and two. On a resolution of an integral
surface containing $C$ we construct a logarithmic differential
from the contact form. We combine logarithmic Bogomolov--Sommese
vanishing with intersection calculations on the resolution to
bound the weighted order of vanishing of a form in terms of its
degree.

The bound in Proposition~\ref{prop:order} involves the minimum of
two quantities. In Subsection~\ref{sec:jets} we first count Taylor
coefficients in an affine chart to show that the smaller of the two
is the one involving $g$. We then use a filtration of the sheaf of
normal jets to estimate the dimension of the space of jets up to
the weight needed to determine a form. To bound $g$, we compare
this estimate with the dimension of the space of forms of the
given degree.

\subsection*{Notation and conventions}

We use Grothendieck's convention for projectivizations. For a
vector bundle $\mathcal E$ on a variety $Z$, we denote by
$\PP_Z(\mathcal E)$, or simply $\PP(\mathcal E)$, the projective
bundle parametrizing hyperplanes in the fibers of $\mathcal E$.
We denote its relative hyperplane line bundle by
$\OO_{\PP(\mathcal E)}(1)$.

For a finite-dimensional complex vector space $W$ and $0\ne w\in W$,
we write $[w]\in\PP(W^\vee)$ for the point corresponding to the
kernel of the evaluation map
\[
 W^\vee\longrightarrow\CC,\qquad \xi\longmapsto\xi(w).
\]

For a closed immersion $i\colon Z\hookrightarrow\PP^N$ and
$m\in\ZZ$, we write $\OO_Z(m)=i^*\OO_{\PP^N}(m)$.

Let $\alpha\in H^0(\mathbb P^3,\Omega^1_{\mathbb P^3}(2))$ be the contact form
defined by $\omega$. For a nowhere vanishing local section $u$ of
$\OO_{\mathbb P^3}(-1)\subset V\otimes\OO_{\mathbb P^3}$, the evaluation of
$\alpha$ on $u^{\otimes2}$ is $\omega(u,du)$. We also view $\alpha$
as a homomorphism $T_{\mathbb P^3}\to\OO_{\mathbb P^3}(2)$ with kernel $\mathcal F$.
For any local expression $\theta$ of $\alpha$, the form
$\theta\wedge d\theta$ is nowhere zero.

For $p\in\mathbb P^3$, choose a nonzero vector $v\in V$ such that $p=[v]$.
The contact plane at $p$ is $H_p=\mathbb P((v^\perp)^\vee)$, and
$T_pH_p=\mathcal F_p$. For an integral curve $C\subset\mathbb P^3$,
we denote its geometric genus by $g(C)$ and its projective tangent
line at a smooth point $p$ by $\ell_p(C)$.

For distinct points $p,q\in\mathbb P^3$, we write $\overline{pq}$ for
the line through them. We call a two-dimensional subspace $E\subset V$
and the corresponding line $\mathbb P(E^\vee)\subset\mathbb P(V^\vee)$
\emph{isotropic} if $\omega$ vanishes on $E\times E$.
The line $\overline{pq}$ is isotropic if and only if $q\in H_p$.

\section{Smooth linearly normal Legendrian curves}\label{sec:covers}

To prove Theorem~\ref{thm:smooth}, we start with the curve of
degree eight in Lemma~\ref{lemma:initial} and iterate the following
construction.

\begin{proposition}\label{prop:cover}
Let $C\subset\PP(V^\vee)$ be a smooth irreducible nondegenerate linearly
normal Legendrian curve of degree $d>3$ and genus $g$. Choose general
points $p,q\in C$. Let $F_p,F_q\in V^\vee$ be linear forms defining
the contact planes $H_p,H_q$, respectively. Put
\[
 r=(F_p/F_q)|_C,\qquad L_{p,q}=\OO_C(1)\otimes\OO_C(-p-q).
\]
Let $\pi\colon Y_{p,q}\to C$ be the normalization of $C$ in
$\CC(C)(\sqrt[3]{r})$.

Then $\pi$ is a cyclic cover of degree three and $Y_{p,q}$ is smooth and
irreducible. There is an isomorphism
$V^\vee\xrightarrow{\sim}H^0(Y_{p,q},\pi^*L_{p,q})$ for which the
complete linear system $|\pi^*L_{p,q}|$ embeds $Y_{p,q}$ in
$\PP(V^\vee)$ as
a nondegenerate linearly normal Legendrian curve of degree $3d-6$
and genus $3g+2d-8$.
\end{proposition}

\subsection{Two contact planes and isotropic secants}
\begin{lemma}\label{lemma:secants}
Let $C\subset\PP(V^\vee)$ be a smooth irreducible nondegenerate Legendrian curve of
degree $d>3$. There exists a dense Zariski open subset $U_{\rm sec}\subset C\times C$ such that
for every $(p,q)\in U_{\rm sec}$ we have $q\notin H_p$ and
\[
H_p|_C=3p+D_p,\qquad H_q|_C=3q+D_q,
\]
where $D_p,D_q$ are reduced effective divisors of degree $d-3$ with disjoint supports
contained in $C\setminus\{p,q\}$. For each $(p,q)\in U_{\rm sec}$, put $\Lambda=H_p\cap H_q$.
The $2(d-3)$ points
\[
\overline{px}\cap\Lambda\quad(x\in\operatorname{Supp}D_p),\qquad
\overline{qy}\cap\Lambda\quad(y\in\operatorname{Supp}D_q)
\]
are pairwise distinct.
\end{lemma}

\begin{proof}
For $a\in C$, let $E_a\subset V$ be the two-dimensional subspace such that
$\ell_a(C)=\PP(E_a^\vee)$. Since $C$ is Legendrian, $E_a$ is isotropic and hence
\[
E_a^\perp:=\{z\in V:\omega(z,e)=0\text{ for all }e\in E_a\}=E_a.
\]
In particular, for any $a,x\in C$ we have $\ell_x(C)\subset H_a$ if and only if
$a\in\ell_x(C)$.

Choose a nonempty open subset $C^\circ\subset C$, a regular function $t$ on $C^\circ$
with $dt$ nowhere zero, and a nowhere vanishing section $v$ of $\OO_C(-1)$ on
$C^\circ$. Thus $a=[v(a)]$ for every $a\in C^\circ$. Write primes for differentiation
with respect to $t$. We have $E_a=\langle v(a),v'(a)\rangle$. Differentiating
$\omega(v,v')=0$ twice gives
\[
\omega(v,v'')=0,\qquad \omega(v,v''')=-\omega(v',v'').
\]
If $\omega(v',v'')$ were identically zero on $C^\circ$, then $v''(a)\in E_a^\perp=E_a$
for every $a\in C^\circ$. Hence $(v\wedge v')'=v\wedge v''$ would be proportional to
$v\wedge v'$. The morphism
\[
C^\circ\longrightarrow\PP((\textstyle\bigwedge^2 V)^\vee),\qquad
a\longmapsto[v(a)\wedge v'(a)]
\]
would have zero differential and hence would be constant. All the lines $\ell_a(C)$
for $a\in C^\circ$ would coincide, contradicting the nondegeneracy of $C$.

After shrinking $C^\circ$, we may assume that $\omega(v',v'')$ is nowhere zero on
$C^\circ$. For $a\in C^\circ$, the function $s\mapsto\omega(v(a),v(s))$ is a local
equation of $H_a|_C$ at $a$. Its first two derivatives vanish at $a$ and its third
derivative is $-\omega(v'(a),v''(a))\ne0$. Thus $H_a|_C$ has multiplicity three at
$a$. Put $D_a=H_a|_C-3a$.

Consider the locally closed subset
\[
I_{\rm sec}=\{(a,x)\in C\times C:a\ne x,\ x\in H_a\}.
\]
Both projections $I_{\rm sec}\to C$ have finite fibers since $x\in H_a$ if and only if $a\in
H_x$ and no plane contains $C$.

Let $Z$ be either $C$ or a fixed isotropic line. Consider the locally
closed sets
\[
\begin{aligned}
I_{\rm tan}&=\{(a,x)\in I_{\rm sec}:x\in\ell_a(C)\},\\
I_Z&=\{(a,x,z)\in I_{\rm sec}\times Z:
z\in\overline{ax}\setminus\{a,x\},\ \overline{ax}\not\subset Z\}.
\end{aligned}
\]
We claim that both sets are finite. Suppose one of them is infinite
and let $T$ be the smooth locus of an irreducible curve in that set.
The projection $I_Z\to I_{\rm sec}$ has finite fibers since
$\overline{ax}\not\subset Z$. Thus in either case the first two
projections $f_1,f_2\colon T\to C$ are nonconstant.

After shrinking $T$, we may assume that $f_1(T),f_2(T)\subset C^\circ$
and that $d(t\circ f_1)$ is nowhere zero. Put $u_i=v\circ f_i$ for
$i=1,2$. On $T$ write primes for differentiation with respect to
$t\circ f_1$. Since $(f_1,f_2)$ maps $T$ to $I_{\rm sec}$ and $C$ is Legendrian,
\[
 \omega(u_1,u_2)=0,\qquad \omega(u_i,u_i')=0\quad(i=1,2).
\]

We show that $f_2(s)\in\ell_{f_1(s)}(C)$ for general $s\in T$.
This is the defining condition for $I_{\rm tan}$. Suppose now that $T\subset I_Z$
and let $f_3\colon T\to Z$ be the third projection. The points
$f_1(s),f_2(s),f_3(s)$ are distinct and collinear. Thus, after shrinking
$T$, we can write $f_3(s)=[u_3(s)]$, where $u_3=u_1+h u_2$ for a
nowhere vanishing regular function $h$ on $T$. Since $Z$ is Legendrian,
\[
 0=\omega(u_3,u_3')
  =h\bigl(\omega(u_1,u_2')+\omega(u_2,u_1')\bigr)
  =2h\,\omega(u_2,u_1'),
\]
where the last equality follows by differentiating $\omega(u_1,u_2)=0$.
Thus $u_2(s)$ is orthogonal to both $u_1(s)$ and $u_1'(s)$, which span
$E_{f_1(s)}$. Since $E_{f_1(s)}^\perp=E_{f_1(s)}$, we obtain
$f_2(s)\in\ell_{f_1(s)}(C)$.

In either case there are regular functions $b,c$ on a nonempty open
subset of $T$ such that $u_2=b u_1+c u_1'$. Since $f_1(s)\ne f_2(s)$,
the function $c$ is nowhere zero. Using $\omega(u_1,u_1'')=0$, we obtain
\[
 0=\omega(u_2,u_2')=c^2\omega(u_1',u_1'')
  =c^2\bigl(\omega(v',v'')\circ f_1\bigr),
\]
contrary to the choice of $C^\circ$.

For $a\in C^\circ$ and $x\in C\setminus\{a\}$ we have
\[
\operatorname{mult}_x D_a\ge2
\quad\Longleftrightarrow\quad \ell_x(C)\subset H_a
\quad\Longleftrightarrow\quad (x,a)\in I_{\rm tan}.
\]
Thus $D_a$ is reduced for all but finitely many $a\in C^\circ$. Since $I_C$ is
finite, only finitely many isotropic lines contain three distinct points of $C$.

For a fixed isotropic line $Z$, only finitely many pairs $(a,x)\in I_{\rm sec}$ satisfy
$\overline{ax}\cap Z\ne\varnothing$. Indeed, if neither $a$ nor $x$ belongs to $Z$,
then $(a,x)$ lies in the image of $I_Z\to I_{\rm sec}$. There are only finitely many pairs in
$I_{\rm sec}$ with $a\in Z$ or $x\in Z$ since $C\cap Z$ is finite and both projections $I_{\rm sec}\to C$
have finite fibers.

Put
\[
R=\{((p,x),(q,y))\in I_{\rm sec}\times I_{\rm sec}:
\overline{px}\cap\overline{qy}\ne\varnothing\}.
\]
The set $R$ is closed in $I_{\rm sec}\times I_{\rm sec}$. Indeed, the two secants meet
if and only if four nonzero vectors representing $p,x,q,y$ are
linearly dependent. Taking $Z=\overline{px}$ shows that the first projection $R\to I_{\rm sec}$ has finite fibers.
Thus $\dim R\le\dim I_{\rm sec}\le1$. Let $\rho\colon R\to C\times C$ send $((p,x),(q,y))$ to
$(p,q)$.

Remove from $C^\circ$ the finitely many points $a$ for which $D_a$ is not reduced or
some isotropic line through $a$ contains two other distinct points of $C$. Put
\[
U_{\rm sec}=\{(p,q)\in C^\circ\times C^\circ:q\notin H_p\}\setminus\overline{\rho(R)}.
\]
The closed subset $\{(p,q)\in C\times C:q\in H_p\}$ has finite fibers over the first
factor, and $\dim\overline{\rho(R)}\le1$. Hence $U_{\rm sec}$ is open and dense in $C\times C$.

Let $(p,q)\in U_{\rm sec}$ and put $\Lambda=H_p\cap H_q$. Since $q\notin H_p$ and $p\notin H_q$,
neither $p$ nor $q$ belongs to $\Lambda$ or to the support of $D_p+D_q$. For
$a\in\{p,q\}$ and $x\in\operatorname{Supp}D_a$, the line $\overline{ax}$ lies in $H_a$
and meets $\Lambda$ in a unique point $r_{a,x}$. If $r_{a,x}=r_{a,x'}$ for distinct
$x,x'\in\operatorname{Supp}D_a$, then $a,x,x'$ lie on the isotropic line
$\overline{ax}$, contrary to the choice of $C^\circ$. Finally, since
$(p,q)\notin\rho(R)$, we have
\[
\overline{px}\cap\overline{qy}=\varnothing
\qquad(x\in\operatorname{Supp}D_p,\ y\in\operatorname{Supp}D_q).
\]
Hence $r_{p,x}\ne r_{q,y}$ and $x\ne y$ for all such $x,y$. Thus the $2(d-3)$ points
on $\Lambda$ are pairwise distinct and $D_p,D_q$ have disjoint supports.
\end{proof}

\subsection{The embedding of the cyclic cover}
\begin{proof}[Proof of Proposition~\ref{prop:cover}]
Put $L_C=\OO_C(1)$. Choose $(p,q)$ in the open subset $U_{\rm sec}\subset C\times C$ of
Lemma~\ref{lemma:secants} and put
\[
D_p=H_p|_C-3p,\qquad D_q=H_q|_C-3q,\qquad \Lambda=H_p\cap H_q.
\]
Since $q\notin H_p$, we can choose a basis $e_0,\ldots,e_3$ of $V$ with dual basis
$X_0,\ldots,X_3$ such that
\[
p=[e_0],\qquad q=[e_3],\qquad
\omega=X_0\wedge X_3-X_1\wedge X_2.
\]
For $0\leq i\leq3$ put $x_i=X_i|_C\in H^0(C,L_C)$. Since $H_p$ and $H_q$ have equations $X_3=0$ and
$X_0=0$, respectively,
\[
\operatorname{div}(x_3)=3p+D_p,\qquad
\operatorname{div}(x_0)=3q+D_q.
\]

Since every nonzero complex number is a cube, rescaling $F_p$ or $F_q$
does not change the field $\CC(C)(\sqrt[3]{r})$. We may therefore take
$F_p=X_3$ and $F_q=X_0$. Then
\[
 r=x_3/x_0,\qquad \operatorname{div}(r)=3p+D_p-3q-D_q.
\]
The orders of $r$ are $1$ on $\operatorname{Supp}D_p$, $-1$ on
$\operatorname{Supp}D_q$ and divisible by $3$ elsewhere. Since
$\deg D_p=d-3>0$, the function $r$ has a simple zero and hence is
not a cube in $\CC(C)$. Choose $y\in\CC(Y_{p,q})$ with $y^3=r$. Then
$\CC(Y_{p,q})=\CC(C)(y)$ is a cyclic extension of $\CC(C)$ of degree three.
The curve $Y_{p,q}$ is smooth and irreducible. The cover $\pi$ is totally
ramified over $\operatorname{Supp}(D_p+D_q)$ and unramified elsewhere.
Riemann--Hurwitz gives
\[
2g(Y_{p,q})-2=3(2g-2)+4(d-3),\qquad g(Y_{p,q})=3g+2d-8.
\]

For $a\in\{p,q\}$ let $R_a$ be the reduced divisor on $Y_{p,q}$ with support
$\pi^{-1}(\operatorname{Supp}D_a)$. Then $\pi^*D_a=3R_a$ and
\[
\operatorname{div}(y)=\pi^*p+R_p-\pi^*q-R_q.
\]
We have $L_{p,q}=L_C(-p-q)$. Put $s_i=\pi^*x_i$ for $0\leq i\leq3$. Let $\iota\colon \pi^*L_{p,q}\hookrightarrow\pi^*L_C$
be the natural inclusion. Since $x_1,x_2$ vanish at $p,q$ and
$\operatorname{div}(s_0)=3\pi^*q+3R_q$, the formula for $\operatorname{div}(y)$ gives
sections $t_i\in H^0(Y_{p,q},\pi^*L_{p,q})$ uniquely determined by
\[
\iota(t_0)=ys_0,\qquad \iota(t_1)=s_1,\qquad
\iota(t_2)=s_2,\qquad \iota(t_3)=3y^2s_0.
\]
We have
\[
\begin{aligned}
\operatorname{div}(t_0)&=\pi^*q+R_p+2R_q,\\
\operatorname{div}(t_3)&=\pi^*p+2R_p+R_q.
\end{aligned}
\]
The only points of $H_p\cup H_q$ at which both $X_1$ and $X_2$ vanish are $p,q$. Thus
$t_1,t_2$ have no common zero on $\operatorname{Supp}(R_p+R_q)$. The four sections
therefore have no common zero and define a morphism
\[
\Phi\colon Y_{p,q}\longrightarrow \PP(V^\vee),\qquad
\Phi=[t_0:t_1:t_2:t_3].
\]

On the open set where $s_0s_3\ne0$, choose local frames of
$\pi^*L_{p,q}$ and $\pi^*L_C$ such that $\iota$ sends the first
to the second. Since $C$ is Legendrian,
\[
\begin{aligned}
t_0\,dt_3-t_3\,dt_0
&=3y^2s_0^2\,dy=s_0^2\,d(y^3)\\
&=s_0\,ds_3-s_3\,ds_0
=s_1\,ds_2-s_2\,ds_1
=t_1\,dt_2-t_2\,dt_1.
\end{aligned}
\]
In this trivialization the difference
$t_0\,dt_3-t_3\,dt_0-t_1\,dt_2+t_2\,dt_1$ represents
$\Phi^*\alpha$. This section of $K_{Y_{p,q}}\otimes(\pi^*L_{p,q})^{\otimes2}$
vanishes on a dense open subset of $Y_{p,q}$, hence on all of $Y_{p,q}$.

Put $Y_{p,q}^\circ=Y_{p,q}\setminus\operatorname{Supp}(R_p+R_q)$. The divisors of $t_0,t_3$ give
$Y_{p,q}^\circ=\Phi^{-1}(\PP(V^\vee)\setminus\Lambda)$. Define $\Psi\colon
\PP(V^\vee)\setminus\Lambda\to \PP(V^\vee)$ by the four cubic forms
\[
\Psi=[27X_0^3:9X_0X_1X_3:9X_0X_2X_3:X_3^3].
\]
Let $\iota_C\colon C\hookrightarrow \PP(V^\vee)$ be the inclusion. Substitution of the
four sections defining $\Phi$ gives
\[
\Psi\circ\Phi=\iota_C\circ\pi
\qquad\text{on }Y_{p,q}^\circ.
\]
Indeed, on the dense open subset where $y$ is finite and nonzero, the four cubic forms
evaluated at $(ys_0,s_1,s_2,3y^2s_0)$ are $27y^3s_0^2(s_0,s_1,s_2,s_3)$. Both
morphisms are defined on all of $Y_{p,q}^\circ$. Since $\pi$ is unramified on $Y_{p,q}^\circ$, the
differential of $\Phi$ is injective there. Moreover, two points of $Y_{p,q}^\circ$ with the
same image under $\Phi$ belong to the same fiber of $\pi$.

Choose a primitive cube root of unity $\zeta$ and let $\sigma$ be the
automorphism of $Y_{p,q}$ over $C$ satisfying $\sigma^*y=\zeta y$. Then
$\sigma^*$ acts on $t_0,t_1,t_2,t_3$ with eigenvalues
$\zeta,1,1,\zeta^2$, respectively. Thus
\[
 \Phi\circ\sigma=\tau\circ\Phi,\qquad
 \tau=[\zeta X_0:X_1:X_2:\zeta^2 X_3].
\]
The projective transformation $\tau$ has order three and its fixed
locus is $\Lambda\cup\{p,q\}$.

The differential of $\Psi$ vanishes at $p$ and $q$. Indeed, in the
affine charts $X_0=1$ at $p$ and $X_3=1$ at $q$, the coordinate
functions of $\Psi$ have no linear terms. Since $\pi$ is unramified
on $Y_{p,q}^\circ$, the differential of $\Psi\circ\Phi=\iota_C\circ\pi$
is injective there. Hence $\Phi(Y_{p,q}^\circ)$ contains neither $p$ nor
$q$. It is also disjoint from $\Lambda$, so every $\tau$-orbit in
$\Phi(Y_{p,q}^\circ)$ has three points. Each unramified fiber of $\pi$ is
a single $\sigma$-orbit. Thus $\Phi$ separates the points of every
such fiber.

For $a\in\{p,q\}$ and $b\in\operatorname{Supp}R_a$, put $x=\pi(b)$ and choose a
nonzero vector $z\in V$ such that $x=[z]$. Since $t_0(b)=t_3(b)=0$ and $\iota$ is an
isomorphism near $b$, we have
\[
\Phi(b)=[0:X_1(z):X_2(z):0]=\overline{ax}\cap\Lambda.
\]
Lemma~\ref{lemma:secants} shows that $\Phi$ is injective on
$\operatorname{Supp}(R_p+R_q)$. Choose $j\in\{1,2\}$ such that $t_j(b)\ne0$. The
divisors of $t_0,t_3$ give
\[
\operatorname{ord}_b(t_0/t_j)=1\quad\text{if }a=p,\qquad
\operatorname{ord}_b(t_3/t_j)=1\quad\text{if }a=q.
\]
Thus $d\Phi_b$ is injective. Since $Y_{p,q}$ is projective and $\Phi$ separates points and
tangent vectors, $\Phi$ is a closed embedding. Its image is Legendrian and has degree
$\deg(\pi^*L_{p,q})=3d-6$.

Since $(\sigma^*)^3=1$, the space $H^0(Y_{p,q},\pi^*L_{p,q})$ is the direct sum
of the eigenspaces of $\sigma^*$ for $1,\zeta,\zeta^2$. The invariant
sections are precisely the pullbacks of sections of $L_{p,q}$ since
$C=Y_{p,q}/\langle\sigma\rangle$. The curve $C$ is nondegenerate and
linearly normal, so $x_0,\ldots,x_3$ form a basis of $H^0(C,L_C)$.
The sections vanishing at both $p$ and $q$ are spanned by $x_1,x_2$.
Thus $t_1,t_2$ form a basis of the invariant subspace.

Let $i\in\{0,3\}$ and let $s$ be a nonzero section of $\pi^*L_{p,q}$ with
the same eigenvalue as $t_i$. The ratio $s/t_i$ is invariant, so
$s/t_i=\pi^*f$ for some $f\in\CC(C)^\times$. At each ramification
point $b$ we have
\[
 3\operatorname{ord}_{\pi(b)}f
 =\operatorname{ord}_b(s)-\operatorname{ord}_b(t_i)\geq-2.
\]
Thus $f$ has no pole at any branch point. The divisors of $t_0$ and
$t_3$ show that the only possible pole of $f$ is a simple pole at
$q$ if $i=0$ or at $p$ if $i=3$. Since $h^0(C,L_C)=4$,
Riemann--Roch gives $g\geq d-3>0$. If $f$ were nonconstant, it
would define a morphism $C\to\PP^1$ of degree one, contradicting
$g>0$. Thus $s$ is a scalar multiple of $t_i$.

Thus $t_0,t_1,t_2,t_3$ form a basis of $H^0(Y_{p,q},\pi^*L_{p,q})$.
The isomorphism
\[
 V^\vee\xrightarrow{\sim}H^0(Y_{p,q},\pi^*L_{p,q}),\qquad
 X_i\longmapsto t_i\quad(0\leq i\leq3)
\]
gives the embedding $\Phi$ defined by the complete linear system
$|\pi^*L_{p,q}|$. Hence $\Phi(Y_{p,q})$ is nondegenerate and
linearly normal.
\end{proof}

\subsection{A curve of degree eight and genus five}

\begin{lemma}\label{lemma:initial}
There exists a smooth irreducible nondegenerate linearly normal Legendrian curve of
degree $8$ and genus $5$ in $\PP(V^\vee)$.
\end{lemma}

\begin{proof}
Let $W$ be the kernel of the linear form on $\bigwedge^2 V$ sending $a\wedge b$ to
$\omega(a,b)$. Fix an isomorphism $\bigwedge^4 V\simeq\CC$. The wedge product defines
a nondegenerate symmetric bilinear form $(x,y)=x\wedge y$ on the five-dimensional
space $W$. Indeed, in a symplectic basis $e_0,e_1,e_2,e_3$ with
$\omega(e_0,e_1)=\omega(e_2,e_3)=1$, the orthogonal complement of
$W$ in $\bigwedge^2V$ is spanned by $e_0\wedge e_1+e_2\wedge e_3$,
whose square under the wedge product is nonzero.

Choose an orthonormal basis of $W$ and let $T_0,\ldots,T_4$ be the dual basis of
$W^\vee$. Let $A_W$ be the endomorphism of $W$ whose matrix in the chosen basis is
diagonal with pairwise distinct entries $\lambda_0,\ldots,\lambda_4$. For $j=0,1,2$
define $Q_j\in\operatorname{Sym}^2 W^\vee$ by
\[
Q_j(x)=(x,A_W^jx)=\sum_{i=0}^4\lambda_i^jT_i(x)^2,\qquad x\in W.
\]
Let $B\subset\PP(W^\vee)$ be the common zero scheme of $Q_0,Q_1,Q_2$.

Let $b\in B$ and choose a nonzero vector $x\in W$ such that $b=[x]$. Put
$v_i=(1,\lambda_i,\lambda_i^2)^t$ for $0\le i\le4$. Since any three of the $v_i$ are
linearly independent and $\sum_i T_i(x)^2v_i=0$, at least four of the $T_i(x)$ are
nonzero. The Jacobian matrix of $Q_0,Q_1,Q_2$ at $x$ has columns $2T_i(x)v_i$,
so it has rank three. In particular, $x,A_W x,A_W^2x$ are linearly
independent, since $dQ_j(x)(y)=2(A_W^jx,y)$ for $y\in W$.

Thus $B$ is a smooth complete intersection of three quadrics. It is
connected, hence irreducible. Fix an isomorphism $\OO_B(1)\simeq K_B$
given by the adjunction formula. Since $\deg B=8$, we have $g(B)=5$.

For each nonzero decomposable bivector $y=a_1\wedge a_2\in W$ put
\[
 U_y=\{z\in V:z\wedge y=0\}=\langle a_1,a_2\rangle.
\]
The plane $U_y$ is isotropic for $\omega$. For $b=[x]\in B$ we have
$x\wedge x=Q_0(x)=0$ and $A_W x\wedge A_W x=Q_2(x)=0$.
Thus both bivectors are decomposable. The planes $U_x$ and $U_{A_W x}$
are distinct since $x$ and $A_W x$ are linearly independent.
Since $Q_1(x)=x\wedge A_W x=0$,
their intersection is a line in $V$. This line depends only on $b$.

Put $\mathcal T=\OO_B(-1)\subset W\otimes\OO_B$. Consider the morphism of vector bundles
\[
\begin{aligned}
\mu\colon V\otimes\OO_B
&\longrightarrow (\textstyle\bigwedge^3 V)^{\oplus2}\otimes\mathcal T^\vee,\\
\mu_b(z)(y)&=(z\wedge y,z\wedge A_W y),\qquad y\in\mathcal T_b=\CC x.
\end{aligned}
\]
Since $\ker\mu_b=U_x\cap U_{A_W x}$ for every $b\in B$, the kernel of $\mu$ is a line
subbundle of $V\otimes\OO_B$. The dual quotient
$V^\vee\otimes\OO_B\twoheadrightarrow(\ker\mu)^\vee$ defines the morphism
\[
\varphi\colon B\longrightarrow \PP(V^\vee),\qquad
\varphi(b)=[u]\quad\text{for any }0\ne u\in\ker\mu_b.
\]

Endow the image $\varphi(B)$ with its reduced scheme structure
and denote it by $C_0$.

Let $\mathcal S=\OO_{\PP(V^\vee)}(-1)\subset V\otimes\OO_{\PP(V^\vee)}$ and let
$\mathcal S^\perp$ be its orthogonal complement with respect to $\omega$. Denote by
$\mathcal E$ the image of the inclusion
\[
\mathcal S\otimes(\mathcal S^\perp/\mathcal S)
\hookrightarrow W\otimes\OO_{\PP(V^\vee)},\qquad
u\otimes\bar v\longmapsto u\wedge v.
\]
For $p\in \PP(V^\vee)$, choose a nonzero vector $u\in V$ such that $p=[u]$. Then
$\mathcal E_p=u\wedge u^\perp$. If $p=\varphi(b)$, both $U_x$ and $U_{A_W x}$ contain $u$
and lie in $u^\perp$. Hence $\mathcal E_p=\langle x,A_W x\rangle$.

Consider the morphism of vector bundles on $C_0$
\[
\Theta\colon \mathcal E|_{C_0}\longrightarrow
(W\otimes\OO_{C_0})/(\mathcal E|_{C_0}),\qquad
\Theta_p(y)=A_W y\bmod\mathcal E_p.
\]
For $p=\varphi([x])$ we have $\Theta_p(x)=0$ and $\Theta_p(A_W x)\ne0$,
since $x,A_W x,A_W^2x$ are linearly independent. Hence $\ker\Theta_p=\CC x$,
and $\ker\Theta$ is a line subbundle of $W\otimes\OO_{C_0}$.
The dual quotient $W^\vee\otimes\OO_{C_0}\twoheadrightarrow(\ker\Theta)^\vee$
defines a morphism
\[
 \psi\colon C_0\longrightarrow\PP(W^\vee),\qquad \psi(\varphi(b))=b.
\]
Since $B$ and $C_0$ are reduced, $\psi$ factors through $B$ and gives
the inverse of $\varphi\colon B\to C_0$. Thus $\varphi\colon B\to\PP(V^\vee)$
is a closed embedding.

Put $p=\varphi(b)$. On an open neighborhood $U_B$ of $b$ choose nowhere vanishing
sections $\xi$ of $\mathcal T$ and $\eta$ of $\varphi^*\mathcal S$. Both $\xi$ and
$A_W\xi$ are sections of $\varphi^*\mathcal E$ on $U_B$. After shrinking $U_B$, choose
regular maps $\eta_1,\eta_2\colon U_B\to V$ such that $\xi=\eta\wedge \eta_1$ and
$A_W\xi=\eta\wedge \eta_2$. Since $A_W$ is self-adjoint and $Q_1$ vanishes on $B$,
\[
0=\tfrac12 d(\xi,A_W\xi)
=(\xi,A_W\,d\xi)=\eta\wedge \eta_1\wedge d\eta\wedge \eta_2.
\]
The vectors $\eta(b),\eta_1(b),\eta_2(b)$ span $\eta(b)^\perp$. Hence
$d\eta_b(\tau)\in\eta(b)^\perp$ for every $\tau\in T_bB$. For $0\ne\tau\in T_bB$ we
obtain
\[
\ell_p(C_0)=\PP\big(\langle\eta(b),d\eta_b(\tau)\rangle^\vee\big)\subset H_p.
\]
Thus $C_0$ is Legendrian.

Put $L_B=\varphi^*\OO_{\PP(V^\vee)}(1)$. Since $\omega$ induces a symplectic form on
$\mathcal S^\perp/\mathcal S$, we have $\det\mathcal E\simeq\mathcal S^{\otimes2}$.
Since $\mathcal E_{\varphi(b)}=\langle x,A_W x\rangle$ for every $b=[x]\in B$,
we have an isomorphism
\[
\mathcal T^{\oplus2}\xrightarrow{\sim}\varphi^*\mathcal E,\qquad
(y,z)\longmapsto y+A_W z.
\]
Taking determinants and dualizing, we obtain an isomorphism
\[
\chi_B\colon L_B^{\otimes2}\xrightarrow{\sim}K_B^{\otimes2}.
\]
In particular, $\deg C_0=\deg L_B=8$.

Put $y_i=T_i|_B\in H^0(B,K_B)$ for $0\le i\le4$. The homogeneous ideal of $B$ is
generated by $Q_0,Q_1,Q_2$. Thus the five sections $y_i$ form a basis of $H^0(B,K_B)$,
and the restriction map
\[
 \operatorname{Sym}^2 W^\vee\longrightarrow H^0(B,K_B^{\otimes2}),
 \qquad F\longmapsto F|_B
\]
has kernel $\langle Q_0,Q_1,Q_2\rangle$. The matrix of coefficients of
$T_2^2,T_3^2,T_4^2$ in $Q_0,Q_1,Q_2$ has columns $v_2,v_3,v_4$ and is
invertible. Hence the twelve sections
\[
 y_0^2,\quad y_1^2,\quad y_i y_j\quad(0\le i<j\le4)
\]
are linearly independent.

For $m=1,2$ let
\[
 \rho_m\colon H^0(\PP(V^\vee),\OO(m))\longrightarrow H^0(B,L_B^{\otimes m}),
 \qquad h\longmapsto\varphi^*h.
\]
For $0\le i<j\le4$, let $q_{ij}$ be the quadric on $\PP(V^\vee)$
corresponding to $(T_i\wedge T_j)|_{\mathcal E}$ under the isomorphism
$(\det\mathcal E)^\vee\simeq\OO_{\PP(V^\vee)}(2)$. Since
$(T_i\wedge T_j)(x,A_W x)=(\lambda_j-\lambda_i)T_i(x)T_j(x)$, we have
\[
 H^0(\chi_B)(\rho_2(q_{ij}))=(\lambda_j-\lambda_i)y_i y_j.
\]
Since $h^0(\PP(V^\vee),\OO(2))=10$, it follows that
\[
 \ker\rho_2=0,\qquad
 H^0(\chi_B)(\operatorname{im}\rho_2)=\langle y_i y_j:0\le i<j\le4\rangle.
\]
In particular, $\rho_1$ is injective and $C_0$ is nondegenerate.

Suppose that $h^0(B,L_B)>4$. Riemann--Roch gives
$h^0(B,K_B\otimes L_B^{-1})>0$. Since $\deg(K_B\otimes L_B^{-1})=0$,
we have $L_B\simeq K_B$. Choose an isomorphism $\delta\colon L_B\to K_B$.
The four-dimensional subspace $H^0(\delta)(\operatorname{im}\rho_1)$
of $H^0(B,K_B)$ meets $\langle y_0,y_1\rangle$ nontrivially. Choose
$c_0,c_1\in\CC$ such that
\[
 0\ne c_0y_0+c_1y_1\in H^0(\delta)(\operatorname{im}\rho_1).
\]
Since $\delta^{\otimes2}$ is a scalar multiple of $\chi_B$, we have
\[
 (c_0y_0+c_1y_1)^2\in H^0(\chi_B)(\operatorname{im}\rho_2)
 =\langle y_i y_j:i<j\rangle.
\]
Since $y_0^2$ and $y_1^2$ are linearly independent modulo
$\langle y_i y_j:i<j\rangle$, we have $c_0^2=c_1^2=0$, a contradiction.
Thus $h^0(B,L_B)=4$, so $\rho_1$ is an isomorphism and $C_0$ is
linearly normal.
\end{proof}

\subsection{Iteration of the construction}
\begin{proof}[Proof of Theorem~\ref{thm:smooth}]
Choose $C_0$ as in Lemma~\ref{lemma:initial}. Since $3d-6>d$ for $d>3$, we can apply
Proposition~\ref{prop:cover} successively to construct $C_{n+1}$ from $C_n$ for every
$n\ge0$.

Write $d_n=\deg C_n$ and $g_n=g(C_n)$. Proposition~\ref{prop:cover} gives
\[
d_{n+1}-3=3(d_n-3),\qquad
g_{n+1}-1=3(g_n-1)+2(d_n-3).
\]
Hence
\[
\frac{g_{n+1}-1}{d_{n+1}-3}
=\frac{g_n-1}{d_n-3}+\frac23.
\]
Since $d_0=8$ and $g_0=5$, we obtain
\[
d_n-3=5\cdot3^n,\qquad
\frac{g_n-1}{d_n-3}=\frac45+\frac{2n}{3}.
\]
Since $n\sim\log d_n/\log 3$, we have
$g_n\sim\frac{2}{3\log 3}\,d_n\log d_n$.
\end{proof}

\section{Singular Legendrian models of self-dual plane curves}\label{sec:singular}

\begin{proof}[Proof of Theorem~\ref{thm:singular}]
Fix an integer $n\geq1$. We use the smooth projective curve $X_{8n}$ and the
rational functions $w,u,\kappa,t$ constructed in
\cite[\S2.5, proof of Proposition~C]{FedorovAppell}. We recall their
definitions. Put
\[
 w_0=-\frac{32n+1}{32n-1},\qquad
 w_j=w_0\frac{j}{4n+j}\quad(1\leq j\leq16n).
\]
The numbers $w_0,\ldots,w_{16n}$ are nonzero and pairwise distinct.
Let $w$ be an affine coordinate on $\PP^1$ and put $a=64n^2-2n$ and $N=(32n+1)a$.
The curve $X_{8n}$ has function field $\CC(w,\kappa)$, where
\[
 \kappa^N=(w-w_0)^{-2n}
 \prod_{j=1}^{8n}(w-w_j)^{j-a}
 \prod_{j=8n+1}^{16n}(w-w_j)^{a-j}.
\]
The extension $\CC(w,\kappa)/\CC(w)$ is cyclic. If its degree
is $m$, then $m$ divides $N$ and $\kappa^m\in\CC(w)$.
Taking orders at $w_1$ and $w_2$ shows that $N/m$ divides both $1-a$
and $2-a$. Hence $m=N$.
Write $w\colon X_{8n}\to\PP^1$ for the morphism of degree $N$
defined by the inclusion $\CC(w)\subset\CC(X_{8n})$. We use $w$
also for the pullback of the coordinate. The other two functions are
\[
 t=\kappa^{32n+1}
 \frac{\prod_{j=1}^{8n}(w-w_j)}{\prod_{j=8n+1}^{16n}(w-w_j)},
 \qquad u=\frac{tw}{\kappa}.
\]
The morphism to the self-dual plane curve in
\cite[Proposition~C]{FedorovAppell} is given by
$[1:u+\kappa:t+(u^2-\kappa^2)/2]$. We use the three functions
$u,\kappa,t$ as affine coordinates in $\PP^3$.

Choose a basis $X_0,\ldots,X_3$ of $V^\vee$ such that
\[
\omega=X_0\wedge X_3-X_1\wedge X_2.
\]
For each closed point $x\in X_{8n}$ put
\[
m_x=\max\{0,-\operatorname{ord}_x u,-\operatorname{ord}_x\kappa,-\operatorname{ord}_x t\},
\qquad D_n=\sum_{x\in X_{8n}}m_x x.
\]
The sections $1,u,\kappa,t$ of $\OO_{X_{8n}}(D_n)$ have no common zero. They define a morphism
\[
\nu_n\colon X_{8n}\longrightarrow\PP(V^\vee),\qquad
\nu_n=[1:u:\kappa:t].
\]
Endow the image $\nu_n(X_{8n})$ with its reduced scheme structure
and denote it by $\Gamma_n$.

Since $\CC(X_{8n})=\CC(w,\kappa)$ and $w=u\kappa/t$, we have
$\CC(X_{8n})=\CC(u,\kappa,t)$. Thus the morphism
$X_{8n}\to\Gamma_n$ induced by $\nu_n$ is the normalization map.
On the affine chart
$\{X_0\ne0\}$ put $z_i=X_i/X_0$ for $i=1,2,3$. Equation~(2.5) of \cite{FedorovAppell}
gives
\[
\nu_n^*(dz_3-z_1\,dz_2+z_2\,dz_1)
=dt-u\,d\kappa+\kappa\,du=0
\qquad\text{on }X_{8n}\setminus\operatorname{Supp}D_n.
\]
The pullback of $\alpha$ to the smooth locus of $\Gamma_n$ vanishes
on a dense open subset, hence everywhere on that locus. Thus
$\Gamma_n$ is Legendrian.

The ramification calculation in \cite[proof of Proposition~C]{FedorovAppell}
shows that $w$ has $64n^2+2n$ distinct points over $\infty$.
At each such point $x$ we have
\[
\operatorname{ord}_x u=\operatorname{ord}_x\kappa=1,
\qquad \operatorname{ord}_x t=32n+1.
\]
Thus $\nu_n$ maps all these points to $[1:0:0:0]$. Since the normalization is an
isomorphism over the smooth locus of $\Gamma_n$, the point $[1:0:0:0]$ is singular on
$\Gamma_n$.

Let $d=\deg\Gamma_n$. Since $\nu_n$ is birational onto $\Gamma_n$ and
$\nu_n^*\OO_{\PP(V^\vee)}(1)\simeq\OO_{X_{8n}}(D_n)$, we have $d=\deg D_n$.

The functions $u,\kappa,t$ are regular on $X_{8n}$ away from the
fibers of $w$ over $w_0,\ldots,w_{16n}$. For $0\leq j\leq16n$ let $h_j$ be the number of
distinct points of $w^{-1}(w_j)$. For $x\in w^{-1}(w_j)$ the table in
\cite[proof of Proposition~C, p.~19]{FedorovAppell} gives
$h_j\cdot\operatorname{ord}_x f$ for $f\in\{u,\kappa,t\}$.
At every point of $w^{-1}(w_0)$ the largest pole order is that of $t$. For $1\le
j\le8n$, only $\kappa$ has poles over $w_j$. For $8n<j\le16n$ and $x\in w^{-1}(w_j)$,
we have $w(x)=w_j\ne0$. Since $w=u\kappa/t$, the entry for $\kappa$ in the same table
gives
\[
\operatorname{ord}_x t-\operatorname{ord}_x u
=\operatorname{ord}_x\kappa
=\frac{a-j}{h_j}>0,
\]
and the formula for $t$ gives $h_j\operatorname{ord}_x t=-(32n+1)j$.
Thus $h_j\operatorname{ord}_x u=-(a+32nj)$ and $u$ has the largest
pole order at $x$. Summing over the distinct points of each
fiber gives
\[
\sum_{x\in w^{-1}(w_j)}m_x=
\begin{cases}
2n(32n+1),&j=0,\\
a-j,&1\le j\le8n,\\
a+32nj,&8n<j\le16n.
\end{cases}
\]
Hence
\[
\begin{aligned}
d&=\sum_{j=0}^{16n}\ \sum_{x\in w^{-1}(w_j)}m_x\\
&=2n(32n+1)+\sum_{j=1}^{8n}(a-j)
+\sum_{j=8n+1}^{16n}(a+32nj)\\
&=4096n^3+128n^2-2n.
\end{aligned}
\]
By \cite[Proposition~C]{FedorovAppell}, the degree of the plane
model is $d_{\rm pl}=8192n^3+256n^2-8n$. Hence
\[
 d=\tfrac12 d_{\rm pl}+2n.
\]
The term $2n$ comes from the fiber over $w_0$. For $1\leq j\leq16n$,
the largest pole order of $u,\kappa,t$ at each point over $w_j$
is half the pole order of $t+(u^2-\kappa^2)/2$. At each of the
$2n$ points over $w_0$ the pole orders of $u,\kappa,t$ are
$32n,1,32n+1$, respectively. Thus $u^2$ gives the leading term
of $t+(u^2-\kappa^2)/2$, whose pole order is $64n$. The contribution
of this fiber to $d-\tfrac12d_{\rm pl}$ is therefore
$2n((32n+1)-32n)=2n$.

Put $g=g(\Gamma_n)=g(X_{8n})$. The cover $w$ has degree $N$ and
is unramified outside $w_0,\ldots,w_{16n},\infty$.
As in \cite[proof of Proposition~C]{FedorovAppell},
$h_j$ is the greatest common divisor of $N$ and the exponent of
$w-w_j$ in the expression for $\kappa^N$. These exponents have
absolute value between $1$ and $a$, so $h_j\leq a=O(n^2)$
uniformly in $j$.
The fiber over $\infty$ also has $O(n^2)$ distinct points.

The ramification indices in a fiber sum to $N$. A fiber with $h$
distinct points therefore contributes $N-h$ to the degree of the
ramification divisor. The Riemann--Hurwitz formula gives
\[
 2g-2=-2N+(16n+2)N+O(n^3)=16nN+O(n^3).
\]
Since $N=2048n^3-2n$, we obtain $g=16384n^4+O(n^3)$.
The degree formula gives $d^{4/3}=65536n^4+O(n^3)$ and $n^3=O(d)$.
Hence $g=\tfrac14d^{4/3}+O(d)$.
\end{proof}

\section{An upper bound for the geometric genus}\label{sec:genus}

To prove Theorem~\ref{thm:upper}, we fix an integral Legendrian curve
$C\subset\PP^3$ of degree $d$. Let $\nu\colon X\to C$ be its
normalization and put
\[
 g=g(X),\qquad U=2g-2,\qquad L=\nu^*\OO_C(1).
\]
We denote the hyperplane class on $\PP^3$ and its pullbacks by $H$,
so $\OO_X(H)\simeq L$.

\subsection{Surfaces of least degree containing the curve}\label{sec:classical}

Let $s$ be the least degree of a surface containing $C$.
The arguments of Levcovitz and McCune~\cite{LM} and
Ballico~\cite{Ballico} give the inequalities
\begin{equation}\label{eq:classical}
 2g\leq 2+(s-2)d,\qquad
 2g\leq 2+2(s-1)d-2\binom{s+2}{3}.
\end{equation}
Both papers use the term \emph{involutive} for Legendrian curves.

Let $T_C=\mathcal{H}om_{\OO_C}(\Omega_C^1,\OO_C)$ be the sheaf of
derivations of $C$. By \cite[Lemma~1]{LM} and \cite[Theorem~1]{Ballico}, the twisted
tangent sheaf $T_C(s-2)$ has a nonzero section. Since derivations
lift to the normalization by Seidenberg's theorem~\cite[\S3]{Seidenberg},
we have $T_C\hookrightarrow\nu_*T_X$. Twisting and applying the
projection formula gives
\[
 T_C(s-2)\hookrightarrow\nu_*(T_X\otimes L^{s-2}).
\]
Thus $T_X\otimes L^{s-2}$ has a nonzero section. Its degree
$2-2g+(s-2)d$ is nonnegative, so
$2g-2\leq(s-2)d$.

For the second inequality in \eqref{eq:classical}, we follow
\cite[proof of Proposition~4]{LM} and \cite[equation~(4)]{Ballico}.
Since no nonzero form of degree $s-1$ vanishes on $C$, restriction
to $C$ followed by pullback to $X$ gives an injection
\[
 H^0(\PP^3,\OO(s-1))\hookrightarrow H^0(X,L^{s-1}).
\]
Since $d>0$, the first inequality in \eqref{eq:classical} implies
$(s-1)d>(s-2)d\geq2g-2$. Riemann--Roch on $X$ therefore gives
\[
 \binom{s+2}{3}\leq h^0(X,L^{s-1})=(s-1)d+1-g.
\]

\begin{corollary}\label{cor:classical}
Every integral Legendrian curve in $\PP^3$ of degree $d$ and geometric
genus $g$ satisfies $g<\frac{\sqrt3}{2}d^{3/2}$.
\end{corollary}

\begin{proof}
Averaging the two upper bounds for $g$ in \eqref{eq:classical} gives
\[
g\le 1-d+\frac{3sd}{4}-\frac12\binom{s+2}{3}
<1-d+\frac{3sd}{4}-\frac{s^3}{12}.
\]
Since
\[
\frac{3sd}{4}-\frac{s^3}{12}
=\frac{\sqrt3}{2}d^{3/2}
-\frac{(s-\sqrt{3d})^2(s+2\sqrt{3d})}{12}
\]
and $d\ge1$, we obtain $g<\tfrac{\sqrt3}{2}d^{3/2}$.
\end{proof}

\begin{corollary}\label{cor:small}
Every integral Legendrian curve in $\PP^3$ of degree $d\leq23$
and geometric genus $g$ satisfies $g<\tfrac12d^{3/2}$.
\end{corollary}

\begin{proof}
For every integer $j\geq1$ put
\[
 B_j=2+2(j-1)d-2\binom{j+2}{3}.
\]
Then $B_{j+1}-B_j=2d-(j+1)(j+2)$. If $d\leq3$, the sequence
$(B_j)$ is nonincreasing, so $2g\leq B_s\leq B_1=0$.

For $4\leq d\leq23$ choose $k$ according to the table
\[
\begin{array}{cccc}
\toprule
 d & k & 2+(k-2)d & B_{k+1}\\
\midrule
 4\leq d\leq10  &3&2+d &6d-38\\
 11\leq d\leq16 &5&2+3d&10d-110\\
 17\leq d\leq23 &6&2+4d&12d-166\\
\bottomrule
\end{array}
\]
If $s\leq k$, the first inequality in \eqref{eq:classical} gives
$2g\leq 2+(k-2)d$. In each row we have $k-2+2/d<\sqrt d$ at the
left endpoint. As $d$ increases, $k-2+2/d$ decreases and $\sqrt d$
increases, so the inequality holds throughout the interval.

If $s\geq k+1$, we have $2g\leq B_s\leq B_{k+1}$, since
$2d\leq(k+2)(k+3)$. In each row the derivative of
$B_{k+1}-d^{3/2}$ with respect to $d$ is
$2k-\tfrac32\sqrt d>0$ throughout the interval. At the right endpoints
the values of $B_{k+1}$ are $22,50,110$, respectively, each less
than the corresponding value of $d^{3/2}$. Hence $2g<d^{3/2}$.
\end{proof}

\subsection{The contact form on a resolution of the curve}\label{sec:resolution}

We shall construct a sequence of point blowups
$\varpi\colon Y\to\PP^3$ such that the composite
$X\xrightarrow{\nu} C\hookrightarrow\PP^3$ factors as
$X\hookrightarrow Y\xrightarrow{\varpi}\PP^3$, where the first
map is a closed immersion with image the strict transform of $C$.
We shall then determine the image of the homomorphism
$\cN_{X/Y}\to\OO_X(2H)$ defined by $\varpi^*\alpha$.

\subsubsection{Projection to a plane}
Choose $p\in\PP^3\setminus C$ such that projection from $p$ maps $C$
birationally onto a plane curve $\Gamma$ and, for each singular point
$c\in C$, we have $c\notin H_p$ and $c$ is the only point of $C$ on
$\overline{pc}$.
Indeed, the triples $(a,b,p)$ with $a,b\in C$, $a\ne b$ and
$p\in\overline{ab}$ form a variety of dimension three. Hence for general
$p\in\PP^3$ only finitely many pairs $(a,b)$ of distinct points project
to the same point. The projection is therefore birational. For each
singular point $c$ we also exclude the plane $H_c$ and the cone over
$C$ with vertex $c$.

Choose coordinates $[X_0:Z:X_1:X_2]$ in which $p=[0:1:0:0]$ and
$\omega=X_0\wedge Z+X_1\wedge X_2$. On $\PP^3\setminus H_p$ put
$z=Z/X_0$, $x=X_1/X_0$, $y=X_2/X_0$. The projection maps
$(z,x,y)$ to $(x,y)$, and in the trivialization given by $X_0^2$ we have
\[
 \alpha=dz+x\,dy-y\,dx,\qquad d\alpha=2\,dx\wedge dy.
\]
The composite $X\to C\to\Gamma$ is the normalization map of $\Gamma$.
In particular, we can use the same local parameter on $X$ for a branch
of $C$ and its image in $\Gamma$.

Over the images of the singular points of $C$ we successively blow up
singular points of the strict transform of $\Gamma$ until it is smooth
there. We allow tangencies with the exceptional curves. This procedure
terminates since blowing up a point of multiplicity $r\geq2$ on an
integral curve on a smooth surface decreases its arithmetic genus by
$r(r-1)/2$, as follows from the adjunction formula. Let $r_a$ be the
multiplicity of the strict transform of $\Gamma$ at the center of the
$a$th blowup.

\subsubsection{Point blowups of the threefold}
For each blowup of the plane we blow up a point of the threefold.
After $i$ steps let $\operatorname{pr}_i$ be the rational map from
the threefold to the surface obtained by the first $i$ plane blowups.
It is the composite of the morphism to $\PP^3$, projection from $p$,
and the rational inverse of the morphism from the surface to $\PP^2$.
Let $P^{(i)}$ be the sum of the total transforms of the $i$ exceptional
divisors on the threefold, with $P^{(0)}=0$.
In the local calculations we use the same notation for functions and
differential forms and their pullbacks.

Fix a singular point of $C$ and denote its image in $\Gamma$ by $b$.
At each stage, let $b'$ be a point of the strict plane curve over $b$.
We claim that all branches of the strict transform of $C$ corresponding
to branches of the strict transform of $\Gamma$ at $b'$ pass through
a single point of the threefold.
We shall also show that $\operatorname{pr}_i$ is regular near
this point and has the form $(u,v,w)\mapsto(u,v)$ in local
coordinates centered at the two points. Define $J$ by
$dx\wedge dy=J\,du\wedge dv$. Then $J$ is a polynomial in $u,v$ and
is a local equation of $P^{(i)}$. We have
\begin{equation}\label{eq:local-contact}
 J=u^\mu v^\tau\epsilon,\qquad
 \alpha=d(Jw)+I(u,v)\,dv,\qquad I(u,v)=2\int_0^u J(s,v)\,ds,
\end{equation}
where $\mu,\tau$ are nonnegative integers and $\epsilon$ is a polynomial
with $\epsilon(0,0)\ne0$. The integral denotes the polynomial primitive
in $u$ with constant term zero. In particular $I/(uJ)$ is regular at
the origin.

Initially, if the singular point has affine coordinates $(z_0,x_0,y_0)$,
take
\[
 u=x-x_0,\qquad v=y-y_0,\qquad
 w=z-z_0+x_0v-y_0u-uv .
\]
Then $J=1$, and \eqref{eq:local-contact} holds with $I=2u$.
All branches over $(x_0,y_0)$ pass through $(z_0,x_0,y_0)$, the only
point of $C$ projecting to $(x_0,y_0)$.

Suppose that \eqref{eq:local-contact} holds after $i$ blowups. On a
branch through the origin let $t$ be a local parameter on $X$. Since
$C$ is Legendrian, the pullback of $\alpha$ to $X$ is zero, so
$d(Jw)=-I\,dv$ on the branch. Since the branch is not contained
in the exceptional locus, $J$ does not vanish identically on it.
Moreover, $Jw$ has value zero at $t=0$.
Since $I/(uJ)$ is regular, we have
\begin{equation}\label{eq:branch-orders}
 \operatorname{ord}_t w\geq
 \operatorname{ord}_t u+\operatorname{ord}_t v .
\end{equation}
Here the order of the zero function is $+\infty$. Indeed, if $u$ or
$v$ is identically zero, then $d(Jw)=0$ and hence $w=0$ on the branch.
Otherwise the order of $I\,dv/dt$ is at least
$\operatorname{ord}_t J+\operatorname{ord}_t u+\operatorname{ord}_t v-1$.

Thus each branch of the strict transform of $C$ has multiplicity
$\min\{\operatorname{ord}_t u,\operatorname{ord}_t v\}$, equal to the
multiplicity of its projection. If the origin is the next plane center, we blow up
the origin of the threefold. Since the multiplicity of a reduced curve
at a point is the sum of its branch multiplicities, the strict transform
of $C$ has multiplicity $r_{i+1}$ at this center.

For each point of the strict plane curve on the new exceptional line
we use one of the two charts
\[
 \begin{array}{lll}
  u=u', & v=u'(v'+c), & l=u',\\
  u=v'(u'+c), & v=v', & l=v',
 \end{array}
\]
where $c\in\CC$ is chosen so that the point is $(u',v')=(0,0)$.
In the corresponding chart of the threefold put $w_1=w/l$.
For $l\ne0$ the two substitutions give
\[
 \operatorname{pr}_{i+1}(u',v',w_1)=(u',v').
\]
This formula extends $\operatorname{pr}_{i+1}$ across $l=0$ in
each of these charts.
On each branch through the new plane point,
$\operatorname{ord}_t l=\min\{\operatorname{ord}_t u,\operatorname{ord}_t v\}$.
Thus \eqref{eq:branch-orders} gives
$\operatorname{ord}_t w>\operatorname{ord}_t l$. All the branches of the strict transform of $C$ over this point
therefore pass through $(u',v',w_1)=(0,0,0)$ in this chart.

In both charts $du\wedge dv=l\,du'\wedge dv'$. Thus $J'=lJ$ is
the new Jacobian determinant and a local equation of $P^{(i+1)}$.
Substituting for $u,v$ in \eqref{eq:local-contact}, we obtain
$J'=(u')^{\mu'}(v')^{\tau'}\epsilon'$ with $\epsilon'(0,0)\ne0$.
Put $I'=2\int_0^{u'}J'(s,v')\,ds$. Since $d\alpha=2\,dx\wedge dy$,
the polynomial one-form
\[
 I\,dv-I'\,dv'
\]
is closed. Both coefficients are divisible in the local ring by $J'$,
since $I/(uJ)$ and $u/l$ are regular and $I'/(u'J')$ is regular.
Choose a polynomial $f$ with $f(0,0)=0$ and $df=I\,dv-I'\,dv'$,
integrating first in $u'$ and then in $v'$. Since both partial
derivatives of $f$ are divisible by $(u')^{\mu'}(v')^{\tau'}$,
every monomial $(u')^j(v')^k$ occurring in $f$ satisfies
\[
 j\geq\mu',\qquad k\geq\tau',\qquad j+k>\mu'+\tau'.
\]
Indeed, at least one of $j,k$ is positive, and differentiation with
respect to that variable decreases its exponent by one.
Hence $f/J'$ is regular and has value zero at the origin. With
$w'=w_1+f/J'$ we obtain $\alpha=d(J'w')+I'\,dv'$. This proves
\eqref{eq:local-contact} at the new point and completes the induction.

Let $n$ be the number of point blowups of the plane. At this stage
the strict transform of $\Gamma$ is smooth over the images of the
singular points of $C$. Since $\operatorname{pr}_n$ is regular at
the corresponding points of the threefold, branches over distinct
points of the strict transform of $\Gamma$ cannot meet. Thus each point of the strict transform
of $C$ over a singular point of $C$ has only one branch. Its multiplicity
equals that of the corresponding plane branch, hence is one. The
strict transform of $C$ is therefore smooth.

Let $\varpi\colon Y\to\PP^3$ be the composite of the point blowups.
Its restriction to the strict transform of $C$ is the normalization
map. Thus there is a closed immersion $X\hookrightarrow Y$
with image the strict transform of $C$ such that
$X\hookrightarrow Y\xrightarrow{\varpi}\PP^3$ is the composite
$X\xrightarrow{\nu} C\hookrightarrow\PP^3$.

Let $P_a$ be the total transform on $Y$ of the exceptional divisor of
the $a$th blowup and put $P=\sum_a P_a$. The order of the ideal of a
point center on each branch is the multiplicity of the branch. Since
the extension of this ideal to the blowup is the ideal of the exceptional
divisor, we have
\[
 P_a\cdot X=r_a,\qquad e:=P\cdot X=\sum_a r_a .
\]
If $C$ is smooth, we take $Y=\PP^3$ and $P=0$.

\subsubsection{The normal bundle of $X$}
The reduced divisor $P_{\rm red}$ has simple normal crossings since
blowing up a point preserves this property for the union of the strict
transforms of the components and the new exceptional divisor.

\begin{proposition}\label{prop:normal}
Let $C\subset\PP^3$ be an integral Legendrian curve of degree $d$
and geometric genus $g$. Let $\varpi\colon Y\to\PP^3$ be the
sequence of point blowups constructed in Subsection~\ref{sec:resolution},
with smooth strict transform $X$. Let $H$ be the pullback of the
hyperplane class and $P$ the sum of the total transforms of the
exceptional divisors. Put
\[
 U=2g-2,\qquad e=P\cdot X,\qquad Q=\OO_X(2H-P).
\]
Write $\mathcal I_X$ for the ideal sheaf of $X$ in $Y$.
Dividing $\varpi^*\alpha$ by local equations of $P$ defines a section
\[
 \widetilde\alpha\in H^0\bigl(Y,\Omega_Y^1(\log P_{\rm red})
                         \otimes\OO_Y(2H-P)\bigr).
\]
Locally along $X$, after trivializing $\OO_Y(2H-P)$, we can write
$\widetilde\alpha=\beta+\delta$, where $\beta$ is a regular one-form
annihilating $T_X$ and
$\delta\in\mathcal I_X\Omega_Y^1(\log P_{\rm red})$.
The restrictions of the local forms $\beta$ to $T_Y|_X$ define a
surjection $\cN_{X/Y}\twoheadrightarrow Q$. Its composite with the
inclusion $Q\hookrightarrow\OO_X(2H)$ is the homomorphism defined by
$\varpi^*\alpha$. Let $M$ be the kernel of the surjection. We have
an exact sequence
\begin{equation}\label{eq:normal}
 0\longrightarrow M\longrightarrow\cN_{X/Y}
    \longrightarrow Q\longrightarrow0
\end{equation}
with
\[
 d_M:=\deg M=U+2d-e,\qquad d_Q:=\deg Q=2d-e.
\]
\end{proposition}

\begin{proof}
At the center of each point blowup, \eqref{eq:local-contact} gives
\[
 \alpha/J=dw+w\,d\log J+u h\,dv,\qquad h=I/(uJ).
\]
In each of the three blowup charts, let $l$ be the exceptional
parameter, equal to $u$, $v$ or $w$. The functions $w/l$ and $u/l$
are regular in the chart. We have
\[
 \frac{\alpha}{lJ}
   =d(w/l)+(w/l)\,d\log(lJ)+(u/l)h\,dv .
\]
This form is logarithmic along the reduced support of the divisor
of $lJ$, including in the chart where $l=w$.
Away from the center the blowup is an isomorphism. Starting with the
regular contact form on $\PP^3$, we thus obtain the section
$\widetilde\alpha$ on all of $Y$.

Off $P_{\rm red}$ we take $\beta=\widetilde\alpha$ in a local
trivialization and $\delta=0$. At a point of $X\cap P_{\rm red}$ use the coordinates
of \eqref{eq:local-contact} on $Y$. If $\mu>0$, then $u|_X$ is
not identically zero and \eqref{eq:branch-orders} shows that
$w|_X/u|_X$ is regular. Choose a regular function $b_u$ near the
point on $Y$ extending this quotient. We have
\[
 w\,d\log u=(w-ub_u)\,d\log u+b_u\,du,
 \qquad w-ub_u\in\mathcal I_X .
\]
If $\tau>0$, we use the same identity with $v$ in place of $u$ and
an extension $b_v$ of $w|_X/v|_X$. Since
$d\log J=\mu\,d\log u+\tau\,d\log v+d\log\epsilon$, this gives
the decomposition $\widetilde\alpha=\beta+\delta$, with coefficient
one at $dw$ in $\beta$. In particular $\beta$ is nonzero as a
covector at the point, even when $X$ is tangent to an exceptional
component.

On $X\setminus P_{\rm red}$ the restriction of $\beta$ to $T_Y|_X$
agrees, in the chosen trivialization, with the contact form divided
by a local equation of $P$. It annihilates $T_X$ there. Since $X$ is
integral, the regular restrictions annihilate $T_X$ everywhere and
agree on overlaps after the changes of trivialization. They define
a nowhere vanishing section of $\cN_{X/Y}^\vee\otimes Q$, hence a
surjection $\cN_{X/Y}\twoheadrightarrow Q$. Multiplication by a local
equation of $P$ recovers the map defined by $\varpi^*\alpha$ since the
two maps agree off $P_{\rm red}$.

The canonical divisor formula for a point blowup of a smooth threefold
gives $K_Y=-4H+2P$. The adjunction formula for $X\subset Y$ gives
$\deg\cN_{X/Y}=U+4d-2e$. Since $\deg Q=2d-e$, we obtain
$\deg M=U+2d-e$.
\end{proof}

\subsection{Orders of vanishing of equations of surfaces}\label{sec:order}

Let $\pi_1\colon Y_1\to Y$ be the blowup of $Y$ along $X$ and let
$E_1=\PP_X(\cN_{X/Y}^\vee)$ be its exceptional divisor. The quotient
$\cN_{X/Y}^\vee\twoheadrightarrow M^\vee$ dual to the inclusion
in~\eqref{eq:normal} defines a section $\sigma_M\colon X\to E_1$
of $E_1\to X$. Put $\Sigma=\sigma_M(X)$. Let $\pi_2\colon Y_2\to Y_1$
be the blowup of $Y_1$ along
$\Sigma$, with exceptional divisor $F$. Put $E=\pi_2^*E_1$. Thus
$E-F$ is the strict transform of $E_1$.

For a nonzero homogeneous form $G$ of degree $m$ on $\PP^3$ put
\[
 v(G)=\operatorname{ord}_F\bigl((\varpi\circ\pi_1\circ\pi_2)^*G\bigr),
\]
where $\varpi\colon Y\to\PP^3$ is the composite of the point blowups.
Since $F$ maps onto $C$, we have $v(G)=0$ if $G$ does not
vanish identically on $C$.

\begin{proposition}\label{prop:order}
Let $C\subset\PP^3$ be an integral Legendrian curve of degree
$d\geq24$ and geometric genus $g$. For the point blowups
$\varpi\colon Y\to\PP^3$ of Subsection~\ref{sec:resolution}, let $X$
be the smooth strict transform of $C$ and $P$ the sum of the total
transforms of the exceptional divisors. Put $U=2g-2$ and $e=P\cdot X$.
Assume $U-d+e/2>0$. Blow up $Y$ along $X$ and then blow up the
image of the section determined by the kernel line bundle in \eqref{eq:normal}. Let $F$ be the exceptional
divisor of the second blowup. For every nonzero homogeneous form
$G$ of degree $m$ on $\PP^3$, let $v(G)$ be the order of its pullback
along $F$. Then
\begin{equation}\label{eq:order}
 m\geq\lambda v(G),\qquad
 \lambda=\min\left\{\frac d4,\frac{U-d+e/2}{d-8}\right\}.
\end{equation}
\end{proposition}

In the next two lemmas and in the first part of the proof of
Proposition~\ref{prop:order}, we assume that $G$ defines an integral
surface $S\subset\PP^3$ containing $C$. Denote the strict transforms of $S$
on $Y$, $Y_1$, and $Y_2$ by $S_Y$, $S_1$, and $S_2$, respectively.
Let $T\to S_2$ be a birational morphism from a smooth projective
surface such that the reduced inverse image $D$ of
$\operatorname{Supp}(P+E)$ has simple normal crossings. We have
the commutative diagram
\[
\begin{tikzcd}[column sep=large,row sep=large]
 T \arrow[r] & S_2 \arrow[r] \arrow[d,hook] &
 S_1 \arrow[r] \arrow[d,hook] & S_Y \arrow[r] \arrow[d,hook] &
 S \arrow[d,hook] \\
 & Y_2 \arrow[r,"\pi_2"'] & Y_1 \arrow[r,"\pi_1"'] &
 Y \arrow[r,"\varpi"'] & \PP^3 .
\end{tikzcd}
\]
We use the same letters for divisors on the threefolds and their pullbacks
to the subsequent threefolds and to $T$. Put
\[
 B_T=2P+E+F-4H\qquad\text{on }T.
\]

\subsubsection{Logarithmic differentials on the resolution of the surface}

\begin{lemma}\label{lem:surface-log}
Let $S\subset\PP^3$ be an integral surface containing the integral
Legendrian curve $C$. Let $S_2\subset Y_2$ be its strict transform
under the blowups of Subsections~\ref{sec:resolution} and~\ref{sec:order}.
Let $T\to S_2$ be a birational morphism from a smooth projective
surface such that $D=(P+E)_{\rm red}$ on $T$ has simple normal
crossings. Then the contact form induces an injection
\[
 \OO_T(P+E-2H)\hookrightarrow\Omega_T^1(\log D).
\]
In particular, the divisor $B_T=2P+E+F-4H$ on $T$ is not big.
\end{lemma}

\begin{proof}
Let $\rho\colon T\to Y$ be the composite
$T\to S_2\hookrightarrow Y_2\xrightarrow{\pi_2}Y_1\xrightarrow{\pi_1}Y$.
The pullback of a local equation of a component of $P_{\rm red}$ is
a unit times a monomial in local equations of the components of $D$.
Consequently the pullback of a logarithmic differential on $Y$ with
poles along $P_{\rm red}$ belongs to $\Omega^1_T(\log D)$.

Consider the section $\widetilde\alpha$ of
$\Omega^1_Y(\log P_{\rm red})\otimes\OO_Y(2H-P)$ from
Proposition~\ref{prop:normal}. We show that, as a logarithmic
one-form on $T$, $\rho^*\widetilde\alpha$ is divisible by a local
equation of $E$. After division we obtain a section of
\[
 H^0\bigl(T,\Omega^1_T(\log D)\otimes\OO_T(2H-P-E)\bigr).
\]
Since $\mathcal I_X\OO_{Y_1}=\OO_{Y_1}(-E_1)$, we have
$\mathcal I_X\OO_T=\OO_T(-E)$. Let $f$ be a local equation of $E$
on $T$. Near $X$, after trivializing $\OO_Y(2H-P)$,
we can write $\widetilde\alpha=\beta+\delta$ as in
Proposition~\ref{prop:normal}, where $\delta$ is a local section of
$\mathcal I_X\Omega^1_Y(\log P_{\rm red})$ and $\beta$ is a regular
one-form whose pullback to $X$ is zero.
Thus $\rho^*\delta/f$ is logarithmic along $D$. The conormal sequence
of $X\subset Y$ gives
$\beta\in\mathcal I_X\Omega^1_Y+\OO_Y\,d\mathcal I_X$.
For every local section $a$ of $\mathcal I_X$, the function
$\rho^*a/f$ is regular and
\[
 \frac{\rho^*(da)}{f}
 =d\left(\frac{\rho^*a}{f}\right)+\frac{\rho^*a}{f}\,d\log f.
\]
Since the support of $E$ is contained in $D$, the form $\rho^*\beta/f$
is also logarithmic along $D$. Thus $\rho^*\widetilde\alpha$ lies in the
subsheaf $\Omega_T^1(\log D)\otimes\OO_T(2H-P-E)$ of
$\Omega_T^1(\log D)\otimes\OO_T(2H-P)$.

Suppose that the restriction of the contact form to the smooth locus
of $S$ were zero. Let $\theta$ be a local expression of the contact
form near a smooth point $x$ of $S$. The pullbacks of $\theta$ and
$d\theta$ to the smooth locus of $S$ would both be zero near $x$.
This is impossible, since $T_xS$ would equal $\ker\theta_x$, on which
$(d\theta)_x$ is nondegenerate. Since
$T\to S$ is an isomorphism over a dense open subset of $S$ disjoint
from $C$, the section on $T$ is nonzero. The corresponding homomorphism
from $\OO_T(P+E-2H)$ is therefore injective.

By logarithmic Bogomolov--Sommese vanishing
\cite[Corollary~6.9]{EV}, the line bundle $\OO_T(P+E-2H)$ has
Iitaka dimension at most one.
Since $E-F$ is effective on $T$ and
$B_T+(E-F)=2(P+E-2H)$, the divisor $B_T$ cannot be big.
\end{proof}

\subsubsection{Intersection numbers on the resolution of the surface}

For each point blowup in $\varpi$, let $\ell_a$ be the multiplicity
of the strict transform of $S$ at the center of the $a$th blowup.
Let $k$ be the multiplicity of $S_Y$ at the generic point of $X$ and
$j$ the multiplicity of $S_1$ at the generic point of $\Sigma$, with
$j=0$ if $\Sigma\not\subset S_1$. We have
\[
 S_Y\sim mH-\sum_a\ell_a P_a,\qquad
 S_1=\pi_1^*S_Y-kE_1,\qquad
 S_2=\pi_2^*S_1-jF.
\]
No $P_a$ contains $X$, so $\pi_1^*P_a$ does not contain $\Sigma$.
Since $E_1$ contains $\Sigma$ with multiplicity one, $v(G)=k+j$.

\begin{lemma}\label{lem:surface-intersections}
Let $G$ define an integral surface $S\subset\PP^3$ of degree $m$
containing the integral Legendrian curve $C$ of degree $d$ and
geometric genus $g$. Let $T\to S_2$ be a resolution as in
Lemma~\ref{lem:surface-log}. At the $a$th point blowup let $r_a$
and $\ell_a$ be the multiplicities of the strict transforms of $C$
and $S$, respectively. Put $U=2g-2$, $e=\sum_a r_a$ and
$B_T=2P+E+F-4H$ on $T$. Let $v(G)$ be the order along $F$ of
the pullback of $G$ to $Y_2$. Then
\[
 \begin{aligned}
 H\cdot B_T&=v(G)d-4m,\\
 B_T^2&=2\bigl[v(G)(U-d+e/2)-m(d-8)\bigr]
       +2\sum_a(r_a-2)\ell_a .
 \end{aligned}
\]
\end{lemma}

\begin{proof}
By the projection formula, the intersection number on $T$ of two
divisors pulled back from $Y_2$ equals their
triple intersection number with $S_2$ on $Y_2$, since $T\to S_2$ is
birational. We recall the intersection formulas for the blowup
$\pi_W\colon\widehat Z\to Z$ of a smooth projective threefold $Z$
along a smooth curve $W$. For its exceptional divisor
$R=\PP_W(\cN_{W/Z}^\vee)$ we have
\[
 (\pi_W)_*R=0,\qquad (\pi_W)_*(R^2)=-[W],\qquad R^3=-\deg\cN_{W/Z}.
\]
Indeed, $\OO_R(R)=\OO_R(-1)$. The class $\xi=c_1(\OO_R(1))$
has degree one on every fiber of $p_W\colon R\to W$ and satisfies
$\xi^2=\xi\,p_W^*c_1(\cN_{W/Z}^\vee)$ in the Chow ring of $R$.

The section $\sigma_M$ satisfies $\sigma_M^*\OO_{E_1}(1)\simeq M^\vee$,
so $E_1\cdot\Sigma=d_M$.
Since $K_{Y_1}=\pi_1^*K_Y+E_1$, the adjunction formula gives
\[
 \deg\cN_{\Sigma/Y_1}
 =U-K_{Y_1}\cdot\Sigma
 =U-K_Y\cdot X-d_M
 =\deg\cN_{X/Y}-d_M=d_Q.
\]
We now compute on $T$. Pushing forward first to $Y_1$ and then to $Y$
gives
\[
 \begin{aligned}
 E^2&=E_1^2\cdot S_1=-S_Y\cdot X+k(d_M+d_Q),\\
 E\cdot F&=jE_1\cdot\Sigma=jd_M,\\
 F^2&=-S_1\cdot\Sigma+jd_Q=-S_Y\cdot X+kd_M+jd_Q.
 \end{aligned}
\]
For every divisor $D'$ on $Y$, intersecting $S_2$ with $D'E$ and
$D'F$ gives $D'\cdot E=k D'\cdot X$ and $D'\cdot F=j D'\cdot X$,
where the left sides are computed on $T$ and the right sides on $Y$.
Hence
\[
 H\cdot(E+F)=v(G)d,\qquad P\cdot(E+F)=v(G)e.
\]

On $Y$ we have $H^3=P_a^3=1$ for every $a$, and all mixed triple
products of $H$ and the $P_a$ are zero. Indeed, at each point blowup
the exceptional plane has normal bundle $\OO_{\PP^2}(-1)$ and the
pullback of every line bundle from the preceding threefold restricts
to the trivial bundle on that plane. Subsequent pullbacks preserve
the triple intersection numbers. Intersecting with $S_Y$ gives
\[
 H^2=m,\qquad H\cdot P=0,\qquad P^2=-\sum_a\ell_a
 \quad\text{on } T.
\]
In particular, $H\cdot B_T=v(G)d-4m$. Since
$S_Y\cdot X=md-\sum_a\ell_a r_a$, we obtain
\[
 \begin{aligned}
 B_T^2
 &= -2S_Y\cdot X+v(G)(2d_M+d_Q+4e-8d)+16m-4\sum_a\ell_a\\
 &=2\bigl[v(G)(U-d+e/2)-m(d-8)\bigr]+2\sum_a(r_a-2)\ell_a,
 \end{aligned}
\]
where we used $d_M=U+2d-e$ and $d_Q=2d-e$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:order}]
First suppose that $G$ defines an integral surface containing $C$.
The divisor $H$ on $T$ is nef. If $H\cdot B_T>0$, then
$H\cdot(K_T-nB_T)<0$ for all sufficiently large integers $n$, so
$h^2(T,\OO_T(nB_T))=h^0(T,\OO_T(K_T-nB_T))=0$. Riemann--Roch gives
\[
 h^0(T,\OO_T(nB_T))\geq
 \frac{n^2}{2}B_T^2-\frac n2 B_T\cdot K_T+\chi(\OO_T).
\]
Thus $B_T^2>0$ would imply that $B_T$ is big, contrary to
Lemma~\ref{lem:surface-log}. Hence $H\cdot B_T\leq0$ or $B_T^2\leq0$.
Every $r_a$ is at least two, so Lemma~\ref{lem:surface-intersections}
gives
\[
 4m\geq v(G)d\qquad\text{or}\qquad
 m(d-8)\geq v(G)(U-d+e/2).
\]
This proves~\eqref{eq:order}. For an irreducible form whose zero locus
does not contain $C$ we have $v(G)=0$. Both the degree and the order
along $F$ add under multiplication, so~\eqref{eq:order} holds for
every nonzero homogeneous form.
\end{proof}

\subsection{Counting normal jets and bounding the genus}\label{sec:jets}

For the two counts of normal jets, we assume that $d\geq24$
and $U-d+e/2>0$.
Let $\lambda$ be as in \eqref{eq:order}. In the proof of
Lemma~\ref{lem:lambda} we choose local coordinates $t,a,b$ near a
smooth point of $C$ in an affine chart, with $C$ given by $a=b=0$.
For a form $G$ of degree $m$, we expand its dehomogenization in
$a,b$. For integers $i,j\geq0$ with $j\leq m$, the coefficient of
$a^ib^j$ is the local expression of a global section of $L^{m-j}$
on $X$. We use upper bounds for $h^0(X,L^{m-j})$ to prove that
$\lambda<d/4$. We then filter the sheaf of normal jets along $X$.
For forms of degree $m$, the number of independent jets up to
weight $m/\lambda$ is at most
\[
 \sum_{\substack{i,j\geq0\\i+2j\leq m/\lambda}}
 h^0(X,L^m\otimes M^{-i}\otimes Q^{-j}),
\]
where $M$ and $Q$ are the line bundles in \eqref{eq:normal}.

\subsubsection{The two weights}
Let $\iota_X\colon X\hookrightarrow Y$ be the inclusion. Dualizing
\eqref{eq:normal} and applying $(\iota_X)_*$ gives an exact sequence
\[
 0\longrightarrow(\iota_X)_*Q^\vee
 \longrightarrow\mathcal I_X/\mathcal I_X^2
 \longrightarrow(\iota_X)_*M^\vee\longrightarrow0.
\]
Let $\mathcal J_2$ be the inverse image of $(\iota_X)_*Q^\vee$
under $\mathcal I_X\to\mathcal I_X/\mathcal I_X^2$.
Locally along $X$, choose generators $a,b$ of $\mathcal I_X$ such that
the conormal class of $b$ generates $Q^\vee$. Since the classes of $a,b$
form a basis of the conormal bundle, this condition is equivalent
to $db$ annihilating $M$ along $X$. Then $\mathcal J_2=(a^2,b)$.
For each positive integer $r\ne2$, put
\[
 \mathcal J_r=\sum_{\substack{k,l\geq0\\ k+2l\geq r}}
                    \mathcal I_X^k\mathcal J_2^l .
\]
Give $a$ weight one and $b$ weight two. For every $r\geq1$ the ideal
$\mathcal J_r$ is locally generated by the monomials $a^ib^j$ with
$i+2j\geq r$. Indeed, each such monomial belongs to
$\mathcal I_X^i\mathcal J_2^j$, and $\mathcal I_X^k\mathcal J_2^l$ is
generated by monomials of weight at least $k+2l$. Thus $\mathcal J_r$
is independent of the choice of $a,b$.

Complete these generators $a,b$ to local analytic coordinates
$(t,a,b)$ on $Y$ with $t|_X$ a parameter on $X$. In the chart of
$Y_1$ given by $b=ab_1$, the curve
$\Sigma$ has equations $a=b_1=0$ since the class of $b$ maps to zero
in $M^\vee$. In the chart of $Y_2$ given by $b_1=ab_2$, we have
$b=a^2b_2$ and $F$ has equation $a=0$. Hence a local expansion
$\sum_{i,j\geq0} f_{ij}(t)a^ib^j$ pulls back to
\[
 \sum_{k\geq0}a^k\sum_{i+2j=k}f_{ij}(t)b_2^j .
\]
For fixed $k$, the monomials in $b_2$ have distinct exponents.
Consequently, if $G$ is a nonzero form on $\PP^3$ and we expand its
pullback in a local trivialization, $v(G)$ is the least $i+2j$ for which
$f_{ij}$ is not identically zero. Indeed, the coefficient of $a^k$ for
this least weight $k$ is nonzero on a nonempty open subset of $F$ in the
analytic topology, and $F$ is irreducible.

For $m\geq1$ put $N_m=\lfloor m/\lambda\rfloor+1$.
Let $\iota_m\colon Z_m\hookrightarrow Y$ be the closed immersion
defined by $\mathcal J_{N_m}$. This ideal is locally generated by
the monomials
$a^ib^j$ with $i+2j>m/\lambda$, since this is equivalent to
$i+2j\geq N_m$. On $Y$ we have
\[
 (\iota_m)_*\OO_{Z_m}(mH)
 \simeq\OO_Y(mH)\otimes(\OO_Y/\mathcal J_{N_m}).
\]
By Proposition~\ref{prop:order}, every nonzero form $G$ of degree $m$
satisfies $v(G)<N_m$. In particular, pullback to $Y$ followed by
restriction gives an injection
\begin{equation}\label{eq:jet-injection}
 H^0(\PP^3,\OO_{\PP^3}(m))
 \hookrightarrow
 H^0(Z_m,\OO_{Z_m}(mH)).
\end{equation}
Indeed, if the image of $G$ is zero, every coefficient $f_{ij}$ of
weight $i+2j<N_m$ is zero.

In both counts we use the triangle
\[
 \Delta_\lambda=\{(u,v)\in\RR^2:u,v\geq0,\ u+2v\leq1/\lambda\}.
\]
For nonnegative integers $i,j$ we have $i+2j<N_m$ if and only if
$(i/m,j/m)\in\Delta_\lambda$. For every continuous function $f$ on
$\Delta_\lambda$ the Riemann sums satisfy
\begin{equation}\label{eq:jet-sums}
 \lim_{m\to\infty}\frac1{m^2}
 \sum_{\substack{i,j\geq0\\i+2j<N_m}} f(i/m,j/m)
 =\iint_{\Delta_\lambda} f(u,v)\,du\,dv .
\end{equation}

\subsubsection{Taylor coefficients in an affine chart}

\begin{lemma}\label{lem:lambda}
Let $C\subset\PP^3$ be an integral Legendrian curve of degree
$d\geq24$ and geometric genus $g$. Consider the sequence of
point blowups $\varpi\colon Y\to\PP^3$ constructed in
Subsection~\ref{sec:resolution}. Let $e$ be the sum of the multiplicities
of the strict transform of $C$ at the successive centers, with $e=0$
if $C$ is smooth. Put $U=2g-2$ and suppose that $U-d+e/2>0$.
Define $\lambda$ as in \eqref{eq:order} by
\[
 \lambda=\min\left\{\frac d4,\frac{U-d+e/2}{d-8}\right\}.
\]
Then $\lambda<d/4$ and $(d-8)\lambda=U-d+e/2$.
\end{lemma}

\begin{proof}
Suppose that $\lambda=d/4$. Choose homogeneous coordinates
$[X_0:Z:X_1:X_2]$ such that $\omega=X_0\wedge Z+X_1\wedge X_2$ and
$C$ meets the chart $X_0\ne0$. Put $z=Z/X_0$, $x=X_1/X_0$, and
$y=X_2/X_0$. If $x|_C$ and $y|_C$ were both constant, $C$ would be
a line. Replacing $(X_1,X_2)$ by $(-X_2,X_1)$ if necessary, we may
assume that $y|_C$ is nonconstant.

Choose a smooth point of $C$ in this chart at which $d(y|_C)\ne0$.
Near this point we can write $C$ in the form
$x=\xi(t)$, $y=t$, $z=\zeta(t)$ for holomorphic functions $\xi,\zeta$.
The morphism $\varpi\colon Y\to\PP^3$ is an isomorphism near this
point. Take local coordinates $(t,a,b)$ given by
\[
 x=\xi(t)+a,\qquad y=t,\qquad z=\zeta(t)+ta+b .
\]
Since $C$ is Legendrian, $\zeta'(t)+\xi(t)-t\xi'(t)=0$. Thus the contact
form $dz+x\,dy-y\,dx$ equals $db+2a\,dt$. Its restriction to
$T_Y|_X$ is $db$, so the class of $b$ generates $Q^\vee$.

On $\CC[X_0,Z,X_1,X_2]$ consider the derivation
\[
 \mathcal D=X_0\frac{\partial}{\partial X_1}+X_2\frac{\partial}{\partial Z}.
\]
For a form $G$ of degree $m$, the coefficient of $a^ib^j$ in
$G(1,\zeta(t)+ta+b,\xi(t)+a,t)$ is
\[
 \frac{1}{i!\,j!}
 \left(\mathcal D^i\frac{\partial^jG}{\partial Z^j}\right)
              (1,\zeta(t),\xi(t),t).
\]
Indeed, $\mathcal D(X_0)=\mathcal D(X_2)=0$, so at $X_0=1$, $X_2=t$ the operator $\mathcal D$
differentiates in the direction $\partial/\partial X_1+t\,\partial/\partial Z$.
The operator $\mathcal D$ preserves the space of forms of each degree. For
$i+2j<N_m$ we have $j\leq m/(2\lambda)\leq m$, so the restriction of
$\mathcal D^i(\partial^jG/\partial Z^j)$ to $C$ pulls back to a section of $L^{m-j}$
on $X$. If all these sections are zero, the expansion
of $G$ has no nonzero coefficient of weight less than $N_m$. If
$G$ were nonzero, we would have $v(G)\geq N_m>m/\lambda$,
contrary to \eqref{eq:order}. Thus $G=0$. Since a line bundle of degree $h$ on $X$
has at most $\max\{h+1,0\}$ independent sections, we obtain
\[
 \binom{m+3}{3}
 \leq\sum_{\substack{i,j\geq0\\i+2j<N_m}} h^0(X,L^{m-j})
 \leq\sum_{\substack{i,j\geq0\\i+2j<N_m}}\bigl((m-j)d+1\bigr).
\]
There are $O(m^2)$ pairs in the sum, so the terms $1$ make no
contribution after division by $m^3$ and passage to the limit.
Using \eqref{eq:jet-sums}, we get
\[
 \frac16\leq\iint_{\Delta_\lambda} d(1-v)\,du\,dv
 =\frac{d}{4\lambda^2}-\frac{d}{24\lambda^3}
 <\frac4d\leq\frac16 .
\]
Hence $\lambda<d/4$, and the formula for $\lambda$ in \eqref{eq:order}
gives $(d-8)\lambda=U-d+e/2$.
\end{proof}

\subsubsection{The filtration of the sheaf of normal jets}

\begin{lemma}\label{lem:jet-integral}
Let $C\subset\PP^3$ be an integral Legendrian curve of degree
$d\geq24$ and geometric genus $g$. Put $U=2g-2$ and let $e$ be the sum of
the multiplicities at the point blowup centers as in
Lemma~\ref{lem:lambda}. Assume $U-d+e/2>0$ and let $\lambda$ be
the minimum in \eqref{eq:order}. For the line bundles in \eqref{eq:normal} put
\[
 d_M=\deg M=U+2d-e,\qquad d_Q=\deg Q=2d-e.
\]
Let $\Delta_\lambda=\{(u,v)\in\RR^2:u,v\geq0,\ u+2v\leq1/\lambda\}$.
Then
\begin{equation}\label{eq:integral}
 \frac16\leq\iint_{\Delta_\lambda}\max\{d-d_M u-d_Q v,0\}\,du\,dv .
\end{equation}
\end{lemma}

\begin{proof}
Fix an integer $r\geq1$. We filter $\OO_Y/\mathcal J_r$ by the images
of the powers of $\mathcal I_X$. Since $\mathcal I_X^r\subset\mathcal J_r$,
it suffices to consider the quotients of consecutive terms of orders
$k$ and $k+1$ for $0\leq k<r$. Since $X$ and $Y$ are smooth,
\[
 \mathcal I_X^k/\mathcal I_X^{k+1}
 \simeq(\iota_X)_*\operatorname{Sym}^k(\cN_{X/Y}^\vee).
\]
For $0\leq j\leq k$ let $\mathcal F_k^j$ be the image on $X$ of
the multiplication map
\[
 (Q^\vee)^{\otimes j}\otimes\operatorname{Sym}^{k-j}(\cN_{X/Y}^\vee)
 \longrightarrow \operatorname{Sym}^k(\cN_{X/Y}^\vee),
\]
and put $\mathcal F_k^j=0$ for $j>k$. In the local basis given by the
classes of $a,b$, the subbundle $\mathcal F_k^j$ is spanned by the
classes of $a^{k-l}b^l$ with $j\leq l\leq k$. Since $a^{k-l}b^l$ has
weight $k+l$, we have
\[
 \frac{\mathcal I_X^k+\mathcal J_r}{\mathcal I_X^{k+1}+\mathcal J_r}
 \simeq(\iota_X)_*\left(
 \frac{\operatorname{Sym}^k(\cN_{X/Y}^\vee)}{\mathcal F_k^{r-k}}
 \right).
\]
Indeed, in the completed local ring $\CC[[t,a,b]]$, the terms of
degree $k$ in $a,b$ of elements of $\mathcal I_X^k\cap\mathcal J_r$
are precisely the $\CC[[t]]$-linear combinations of $a^{k-l}b^l$
with $0\leq l\leq k$ and $k+l\geq r$. These monomials generate the
completed stalk of $(\iota_X)_*\mathcal F_k^{r-k}$.

For $0\leq j\leq k$ the quotient
$\mathcal F_k^j/\mathcal F_k^{j+1}$ is isomorphic to
$M^{-(k-j)}\otimes Q^{-j}$, since $\cN_{X/Y}^\vee/Q^\vee\simeq M^\vee$.
Take $r=N_m$. Refining the filtration by the images of
$(\iota_X)_*\mathcal F_k^j$ and tensoring with $\OO_Y(mH)$ gives
a filtration of $(\iota_m)_*\OO_{Z_m}(mH)$ with one quotient
\[
 (\iota_X)_*(L^m\otimes M^{-i}\otimes Q^{-j})
\]
for each pair of nonnegative integers $i,j$ with $i+2j<N_m$, where
$i=k-j$. Taking global sections and using \eqref{eq:jet-injection},
we obtain
\[
 \begin{aligned}
 \binom{m+3}{3}
 &\leq\sum_{\substack{i,j\geq0\\i+2j<N_m}}
       h^0(X,L^m\otimes M^{-i}\otimes Q^{-j})\\
 &\leq\sum_{\substack{i,j\geq0\\i+2j<N_m}}
        \max\{md-i\deg M-j\deg Q+1,0\}.
 \end{aligned}
\]
Removing the summand $1$ inside the maximum changes the sum by at
most the number of pairs $(i,j)$, which is $O(m^2)$. Dividing by $m^3$
and applying \eqref{eq:jet-sums} gives \eqref{eq:integral}.
\end{proof}

\subsubsection{The numerical estimate}

\begin{proof}[Proof of Theorem~\ref{thm:upper}]
Corollary~\ref{cor:small} proves the theorem for $d\leq23$. Suppose
that $d\geq24$. We first prove
\begin{equation}\label{eq:effective-U}
 U\leq(d-4)^{3/2}+18 .
\end{equation}
We may assume that $U\geq(d-4)^{3/2}$. Put $t=\sqrt d$.
Since the function $s\mapsto s^{3/2}$ is convex on $[0,\infty)$, we
have $(d-4)^{3/2}\geq d^{3/2}-6\sqrt d=t^3-6t$. Thus
$U-d+e/2\geq t^3-t^2-6t>0$.
Lemma~\ref{lem:lambda} gives
\[
 \lambda\geq\frac{t^3-t^2-6t}{t^2-8}
      =t-1+\frac{2t-8}{t^2-8}\geq t-1>1 .
\]

Put $f(u,v)=d-d_M u-d_Q v$. The integral of an affine function over a triangle
is the area of the triangle times the mean of the values at its vertices.
Thus
\[
 \iint_{\Delta_\lambda} f(u,v)\,du\,dv
   =\frac{3d\lambda-d_M-d_Q/2}{12\lambda^3}.
\]
Since $d_Q=2d-e\leq2d$, we have $f(0,1/(2\lambda))>0$.
Put $\eta=d_M-d\lambda$. At the other two vertices we have $f(0,0)=d$
and $f(1/\lambda,0)=-\eta/\lambda$.
If $\eta\leq0$, then $f\geq0$ on $\Delta_\lambda$.
If $\eta>0$, then $d_M>d\lambda$ and $d_M-d_Q/2>d(\lambda-1)>0$.
In this case $\Delta_\lambda\cap\{f\leq0\}$ is a triangle with base
$[d/d_M,1/\lambda]$ on the $u$-axis. Its base has length $\eta/(d_M\lambda)$.
Solving $f(u,v)=0$ and $u+2v=1/\lambda$ gives the height
$\eta/(2\lambda(d_M-d_Q/2))$. The integral of $-f$ on this triangle is
therefore
\[
 \frac12\cdot\frac{\eta}{d_M\lambda}\cdot
 \frac{\eta}{2\lambda(d_M-d_Q/2)}\cdot\frac{\eta}{3\lambda}
 =\frac{\eta^3}{12\lambda^3 d_M(d_M-d_Q/2)}.
\]
It follows from \eqref{eq:integral} that
\begin{equation}\label{eq:jet-cubic}
 2\lambda^3\leq3d\lambda-d_M-d_Q/2+K,\qquad
 K=\begin{cases}
 0,&\eta\leq0,\\
 \dfrac{\eta^3}{d_M(d_M-d_Q/2)},&\eta>0.
 \end{cases}
\end{equation}

By Proposition~\ref{prop:normal} and Lemma~\ref{lem:lambda},
\[
 d_M=U+2d-e=(d-8)\lambda+3d-3e/2,\qquad
 d_M+d_Q/2=4U-3(d-8)\lambda .
\]
Hence $\eta\leq3d$. If $\eta>0$, we get
\[
 \frac K4\leq\frac{27d}{4\lambda(\lambda-1)}
       \leq\frac{27t^2}{4(t-1)(t-2)}\leq18 ,
\]
since $t-1\geq3t/4$ and
$t-2\geq t/2$ for $t\geq4$. If $\eta\leq0$, then $K=0$, so
$K/4\leq18$ in both cases. Substituting for $d_M+d_Q/2$ in
\eqref{eq:jet-cubic} gives
\[
 U\leq\tfrac32(d-4)\lambda-\tfrac12\lambda^3+K/4
 \leq(d-4)^{3/2}+18,
\]
since the function $\lambda\mapsto\tfrac32(d-4)\lambda-\tfrac12\lambda^3$
attains its maximum on $[0,\infty)$ at
$\lambda=\sqrt{d-4}$. As $U=2g-2$, inequality \eqref{eq:effective-U}
gives $g\leq\tfrac12(d-4)^{3/2}+10$. Finally, the tangent
line to the graph of $s\mapsto s^{3/2}$ at $s=d-4$ gives
$d^{3/2}-(d-4)^{3/2}\geq6\sqrt{d-4}>20$ for $d\geq24$, so
$g<\tfrac12 d^{3/2}$.
\end{proof}

\subsection*{Arithmetic genus}
Choose coordinates $[X_0:X_1:X_2:X_3]$ in which
$\omega=X_0\wedge X_3-X_1\wedge X_2$. For every integer $a\geq2$ let
$C$ be the projective closure of the curve parametrized by
\[
 [1:t^a:t^{a+1}:t^{2a+1}/(2a+1)] .
\]
The pullback of the contact form is
$t^{2a}dt-(a+1)t^{2a}dt+a t^{2a}dt=0$.
Since $t=X_2/X_1$ on a dense open subset of $C$, its geometric genus
is zero. On the smooth quadric $(2a+1)X_0X_3=X_1X_2$ the two projections
to $\PP^1$ restrict to the maps given by $t^a$ and $t^{a+1}$ on the
normalization. Up to interchanging the two rulings, $C$ has bidegree
$(a,a+1)$, so its degree is $2a+1$ and its arithmetic genus is
$a(a-1)$. Thus the bound in Theorem~\ref{thm:upper} does not hold
if one replaces the geometric genus by the arithmetic genus.

\subsection*{Questions}
Is there a constant $\varepsilon>0$ such that, for infinitely many positive
integers $d$, there exists a smooth irreducible Legendrian curve in
$\PP^3$ of degree $d$ and genus at least $d^{1+\varepsilon}$?

What is the infimum of the real numbers $\beta$ for which there is
a constant $c>0$ such that $g\leq c\,d^\beta$ for every integral
Legendrian curve in $\PP^3$ of degree $d$ and geometric genus $g$?
Theorems~\ref{thm:singular} and~\ref{thm:upper}
place this infimum in $[4/3,3/2]$.

\subsection*{AI disclosure}
The author used ChatGPT (OpenAI) to help develop and draft mathematical
arguments and examples, search the literature, edit the prose, and
prepare the \LaTeX{} source.

\bibliographystyle{amsplain}
\bibliography{genus_bounds_Legendrian_curves}
\end{document}